\documentclass[12pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=149mm,textheight=224mm,headheight=16pt,headsep=9mm,footskip=12mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{deep}{RGB}{25,66,88}
\hypersetup{colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,
pdftitle={Exact tensor rank in graded Gorenstein multiplication},
pdfauthor={David Ganz (contributor)},pdfsubject={Bilinear complexity and Gorenstein algebras}}
\setlist[enumerate]{label=\textnormal{(\roman*)},leftmargin=2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}

\newcommand{\kk}{\Bbbk}
\newcommand{\base}{\Lambda}
\newcommand{\rk}{\operatorname{rk}}
\renewcommand{\wr}{\operatorname{wr}}
\newcommand{\sr}{\operatorname{sr}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\oo}{\mathcal O}

\newcommand{\cL}{\mathcal L}
\newcommand{\cW}{\mathcal W}

\newcommand{\tens}{\otimes}

\newcommand{\mx}{\mathfrak m}

\newcommand{\one}{\mathbf{1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\bfseries Exact tensor rank in graded\\ Gorenstein multiplication}
\author{David Ganz\\[-1pt]\small Research sponsor}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each three-way format we construct a family of standard graded
commutative algebras of Hilbert function $(1,n,n,1)$.
The multiplication table is affine linear in the input tensor.
The bilinear complexity of full unital multiplication, its symmetric
bilinear complexity and the weighted Waring rank of the socle
cubic of the product all equal the input rank plus the same explicit
constant. This holds over every nonzero commutative local ring in
which six is invertible. The fibres are Gorenstein.

Every algorithm decodes on a suitable open set, and a polynomial
encoding has a regular left inverse on a single open set.
Consequently the existence of a point of any finitely presented
affine family can be tested by a one-product difference in these
costs, with only one variable structure constant per parameter.
The test includes nonreduced local rings.

Over the real and complex numbers we compare the least sums of
products of factor norms at corresponding lengths. For constant
minimum length we characterize the continuous radial exponents
of this quantity as the nonnegative rational piecewise linear
homogeneous functions. A single extra product permits bounded
cost throughout each realizing family.
\end{abstract}

\clearpage
\tableofcontents

\section{Introduction}\label{intro}

A multiplication algorithm for an algebra takes two elements,
forms a list of products of linear measurements and recombines
the answers linearly. The same format describes an arbitrary
bilinear map. Associativity, a unit and a perfect pairing are
severe restrictions on the possible coefficients of that map.
We ask how much they restrict its minimum number of products.

We give a construction in which the entire variation of the
minimum number is that of an arbitrary three-way tensor.
There is a large fixed cost. Its precise value matters, since a
one-unit uncertainty would already lose some of the arithmetic
information we want to retain. A second requirement is that
the answer be unchanged if each product must use the same
measurement on both inputs. A stronger requirement uses the
perfect pairing to impose symmetry in all three slots.

The rank in this paper always concerns an exact identity.
Linear operations are free. We put $\base=\Z[1/6]$.
All rings are commutative with identity and a local ring is
nonzero. Algebra multiplication is unital throughout. Over a
field the word local applied to the constructed graded algebra
refers to its unique maximal ideal. Over a local base we work with
a finite free algebra whose positive degree ideal is nilpotent
and whose quotient by that ideal is the base.

\subsection{Main results}

Fix a format $(a,b,c)$ with positive entries and set
\begin{align}
 m&=a+b+c,\qquad
 h=\binom{a+1}{2}+\binom{b+1}{2}+\binom{c+1}{2},\label{sizes}\\
 n&=m+h,\qquad D=3h+3(n+1).\nonumber
\end{align}
An input $T$ is a trilinear form on based free modules of
these ranks. For an algebra $A$ write $\mu_A$ for its multiplication.
Given a specified top-degree coordinate $\epsilon$, write
\[
 \tau_A(u,v,w)=\epsilon(uvw),\qquad G_A(u)=\epsilon(u^3).
\]
The rank $\sr(\mu_A)$ uses products $\ell(u)\ell(v)$.
The rank $\wr(G_A)$ uses cubes $\lambda\ell^3$ with coefficients
in the base ring. Allowing weights matters even over fields.

\begin{mainthm}[Exact cost]\label{A}
There is a family $A_T$ of associative commutative algebras,
standard graded and free of rank $2n+2$, with table entries
affine linear over $\base$ in the entries of $T$. Its field
fibres are local Gorenstein algebras with Hilbert function
$(1,n,n,1)$. Over every local $\base$-algebra $B$ one has
\begin{equation}\label{mainid}
 \boxed{\ \rk(\mu_{A_T})=\sr(\mu_{A_T})=\wr(G_{A_T})
                 = D+\rk(T).\ }
\end{equation}
The trilinear tensor of multiplication becomes $\tau_{A_T}$
by a fixed coordinate permutation on the output side.
\end{mainthm}

Here and below, $\rk$ denotes ordinary tensor rank over the ring
in use. A tensor with nonzero nilpotent entries
cannot be replaced by its image in the residue field when
computing $\rk$. The residue field will serve only to choose
invertible minors.

\begin{mainthm}[Maps on algorithms]\label{B}
For every $r\geq 0$ there is a polynomial encoding of lists of
$r$ products for $T$ into lists of $D+r$ weighted cubes for $G_{A_T}$.
After the pairing identification and expansion into ordered
factors, an open cover of the scheme of ordinary lists of length
$D+r$ carries regular decoders to lists of length $r$ for $T$.
One open contains the full image of the encoding, and its decoder
is a left inverse. All assertions hold over the space of input
tensors, including after arbitrary base change.
\end{mainthm}

Theorem~\ref{B} uses lists of factors, with zeros allowed.
We describe the change to lists of terms at a minimum length
in Section~\ref{termsection}. The decoders on different opens
need not agree. Thus there is no assertion of a single
canonical decoder for arbitrary lists.

\begin{mainthm}[One variable structure constant per parameter]\label{C}
Let $P$ be affine and finitely presented over
$\A^s_{\base}$. There is an integer $N$ and a family $A(t)$ of
the same graded type as in Theorem~\ref{A} such that each
parameter occurs in only one entry of the multiplication table,
linearly with coefficient one. These entries are distinct.
At $t\in B^s$ over any local $\base$-algebra $B$, all three
costs are
\begin{equation}\label{test}
                    N+\one_{\{P_t(B)=\varnothing\}} .
\end{equation}
The length-$N$ algorithm schemes admit regular maps to $P$
on open covers over the base. In each model $P$ is a retract
of an open of the algorithm scheme.
\end{mainthm}

The assertion about individual entries refers to the entire
ordered multiplication table in one homogeneous basis.
Commutativity alone would duplicate a varying off-diagonal
entry. We vary only squares of degree-one basis vectors.
The case of one parameter gives a line in the space of tables.

The last two theorems concern Euclidean norms on coordinate
spaces over $\R$ and Hermitian norms over $\C$. For any trilinear
tensor $S$ define
\[
 m_k(S)=\inf\left\{\sum_{\nu=1}^k
 \|a_\nu\|\,\|b_\nu\|\,\|c_\nu\|:
     S=\sum_{\nu=1}^k a_\nu\tens b_\nu\tens c_\nu\right\}.
\]
The value is $+\infty$ when the list does not exist. Analogous
quantities $m_k^{\rm sym}$ and $m_k^{\rm W}$ impose the
corresponding symmetries. We call the sum the mass of the
list. In bilinear stability analysis it is also called the
growth factor \cite{dailim}.

\begin{mainthm}[Mass comparison]\label{D}
There are constants $c_0,C_0>0$ depending only on the format and
the fixed choices such that, for every $T$ and every $r\geq0$,
\begin{align}
 c_0(1+m_r(T))&\leq m_{D+r}(\mu_{A_T})
 \leq m_{D+r}^{\rm sym}(\mu_{A_T})\nonumber\\
 &\leq m_{D+r}^{\rm W}(G_{A_T})
 \leq C_0(1+m_r(T)).\label{growth}
\end{align}
\end{mainthm}

The constants do not depend on the number of terms. Optimizing over
all lengths would lose the distinction in our next result.

For $w\in\R_{\geq0}^s$ and $0<z<1$ use the notation
$z^w=(z^{w_1},\ldots,z^{w_s})$. If $M(t)$ is the least mass
at the minimum length of a family, its radial exponent is
\begin{equation}\label{exponent}
 E(w)=\lim_{z\downarrow0}
          \frac{\log(1+M(z^w))}{\log(1/z)} .
\end{equation}
A rational piecewise linear homogeneous function will mean a
function linear with rational coefficients on each closed cone
of a finite rational polyhedral subdivision of the orthant.
In particular it is continuous.

\begin{mainthm}[Continuous radial exponents]\label{E}
For polynomial families of tensors with constant minimum length
on $(0,1]^s$, the exponent \eqref{exponent} exists in each
applicable model. If continuous, it is a nonnegative rational
piecewise linear homogeneous function.

Conversely, every such function occurs simultaneously for the
three masses at minimum length in Theorem~\ref{A}, over both
$\R$ and $\C$, for a single rational family with just one varying
table entry per parameter. All three minimum lengths have
the same constant value $N$ on the closed unit polydisc.
At length $N+1$ all three minimum masses are bounded there.
\end{mainthm}

For instance every positive rational $p$ is possible as the
order of growth $|t|^{-p}$ for optimal algorithms of a
one-entry family. The algebra at $t=0$ still has an algorithm
at the same minimum length. The singular behavior concerns
the costs of the terms of the algorithms as the parameter
approaches zero.

\subsection{Relation to earlier work}

The rank of the multiplication tensor is a central invariant
of algebraic complexity theory \cite{bcs}. The lower bound
of Alder and Strassen \cite{as} relates it to the dimension
and the number of maximal two-sided ideals. For a local
algebra of dimension $2n+2$ over a field this gives $4n+3$.
Bl\"aser \cite{blaser} classified the case of equality in the
general bound. In our family the excess is
\begin{equation}\label{excess}
        D+\rk(T)-(4n+3)=2h-m+\rk(T).
\end{equation}
Thus there is room for arbitrary rank variation above a
specific positive excess. Work on degeneration of algebras
such as \cite{blaelys} concerns, among other questions,
the smaller cost allowed by passage to a limit. Our substitution
arguments require actual decompositions.

The cubic construction of a Gorenstein algebra is part of
the duality theory of Artin algebras \cite{mac,ik,jel}.
The particular graded product in Section~\ref{goren} appears
in \cite[Proposition 15.1]{ganz}. The task here is to pay for
the terms involving the unit exactly. In one direction they
can be eliminated in the three slots separately. In the other
direction they must be inserted while keeping all slots
symmetric. A four-cube identity allows us to do this by
replacing a basis chosen from a Waring expression.

Our first layer of symmetrization uses the three-block
construction of Shitov \cite[Definitions 17--18 and Lemmas
22--23]{shitovrank}. The distinction between ordinary and
symmetric tensor rank goes back well before that reduction,
see for example \cite{comon}. General equality fails over
the complex numbers \cite{shitovcounter}. We prove equality
on a specific family, preserving the ordered factors on a
section even over nonreduced rings. We use weights throughout,
so a single set of formulas works over the rationals as well
as the real and complex numbers.

Polynomial feasibility is a natural comparison problem for
rank \cite{hastad,hl,shitovrank,ss}. Matrix completion
offers another comparison via \cite{bfs}. Theorem~\ref{C}
requires a little more than a decision reduction. We need a
uniform lower bound on all fibres, a bounded alternative
when the lower bound is unavailable and an inverse on a
specified open set. The use of product matrices is related
to the incidence constructions in Alter's preprints
\cite{alter,altertwo}. We prove the matrix statements we use,
including their functorial and quantitative forms, in
Sections~\ref{matrix} and~\ref{matrixmass}.

The failure of closedness for bounded tensor rank and the
resulting approximation problems have been studied extensively
\cite{desilva,alter,altertwo}. Our numerical question fixes an
exactly representable input at every parameter, including the
limit. The minimum mass without a length constraint is associated
with the nuclear norm \cite{fl,dailim}. The length constraint
here is essential to the radial classification. On the upper
bound side our use of semialgebraic sets is related to the
polyhedral structure of logarithmic limit sets
\cite{alessandrini}. On the realization side we use the
lattice representation of piecewise linear functions
\cite{ovch} and keep track of the intermediate quantities
in the equations used to realize them.

\subsection{Proof structure}

There are three operations. First, a trilinear form becomes
a cubic with three distinguished blocks of original variables
and one block of auxiliary variables. Exactly $3h$ terms are
added. Second, this cubic becomes the cubic of unital multiplication
under a perfect pairing. Exactly $3(n+1)$ more terms are
added. In the proof we treat this second operation first to
isolate the role of the algebra. Third, for the point tests
and the numerical applications, the initial trilinear form is
built from a space of matrices whose rank-one directions
outside a hyperplane record affine witnesses.

Each operation comes with an upper construction and a lower
argument. In the lower argument the given algorithm is arbitrary.
The successive losses are counted by disjoint labels, so the
lower estimates are additive without an appeal to any general
additivity assertion for tensor rank. We then follow the
same reductions on norms. The resulting comparison turns
growth questions into elementary bounds on witnesses of
polynomial equations.

\section{Ranks, coordinates and list schemes}\label{conventions}

\subsection{Three cost models}

Let $B$ be a $\base$-algebra and $U,V,W$ finite free $B$-modules.
We use $U^\vee=\Hom_B(U,B)$. The tensor of a bilinear map
$U\times V\to W$ lies in $U^\vee\tens V^\vee\tens W$.
For an arbitrary tensor $S$ in a tensor product of three
free modules, its rank is the smallest $k$ admitting
\begin{equation}\label{list}
 S=\sum_{j=1}^k a_j\tens b_j\tens c_j .
\end{equation}
Zero factors are permitted. All tensors will be presented
in bases and we work with equality of their coefficients.
In a bilinear algorithm the factor $c_j$ is an output vector.
No inverses depending on the two runtime inputs are allowed.

If $U=V$, a symmetric bilinear algorithm requires
$a_j=b_j$ for every $j$. When $W=U^\vee$ and the tensor
is symmetric in all three slots we can further require
\[
       S=\sum_{j=1}^k\lambda_j\ell_j^{\tens 3}.
\]
We identify such expressions with polynomial identities
$F=\sum_j\lambda_j\ell_j^3$ in the symmetric algebra, with
$F(x)=S(x,x,x)$. This is formal polynomial equality.
The distinctions matter over small finite rings and over
rings with zero divisors.

Since $6$ is invertible, polarization gives inverse linear
isomorphisms between homogeneous cubics and symmetric
trilinear forms on any based free module. Explicitly,
\begin{align}
6T_F(x,y,z)={}&F(x+y+z)-F(x+y)-F(x+z)-F(y+z)\nonumber\\
              &+F(x)+F(y)+F(z).\label{polar}
\end{align}
Equality follows on each monomial, allowing repeated
indices. Conversely the right side on substituting
$F(x)=S(x,x,x)$ is $6S(x,y,z)$ for symmetric $S$.

The convention on weights gives the two expressions
\[
 (\lambda\ell,\ell,\ell),\qquad
 (\ell,\ell,\lambda\ell)
\]
for a weighted cube as an ordinary list term. The first
will be used when tracking a particular choice of pivots.
The second realizes a symmetric bilinear algorithm with
output $\lambda\ell$. No extraction of a root of $\lambda$
is needed in either convention.

\subsection{Relative list schemes}

Fix coordinates for all modules. A tensor $S$ varying over a
base $Y$ is a collection of regular functions on $Y$. Denote
by $\cL_k(S)$ the closed subscheme of the product of $Y$ with
the affine space of $k$ triples of factors cut out by
\eqref{list}. Neither freeness of the span of a factor nor
nonvanishing of any term is imposed. Define $\cL_k^{\rm sym}(S)$
by identifying the first two factors and $\cW_k(F)$ by using
weights and forms in the cubic identity. These are
\emph{ordered} schemes. All morphisms in the paper respect
the indicated base.

For example $\cL_k(S)$ has coordinates $a_{ij},b_{ij},c_{ij}$
with one equation
\[
      \sum_{j=1}^k a_{uj} b_{vj} c_{wj}=S_{uvw}
\]
for every triple of indices $(u,v,w)$. This description
commutes with every change of base. When the base is a
point over a field, reducing these equations to their
solution sets would discard a feature of our application
to nilpotent parameters.

A formula involving the inverse of a minor is a morphism
on the open on which that minor is invertible. To see that a
collection of such opens covers a scheme, it suffices to
check the residue fields of its points. To check an identity
of morphisms on one of these opens, a residue-field calculation
alone is generally insufficient. We will establish the
identities by operations in the localized coordinate rings.

\begin{rem}\label{unitremark}
Given a $B$-point with $B$ local and a covering by opens,
there is one open through which the entire point factors.
Indeed the inverse image of an open containing the closed
point of $\Spec B$ is the whole spectrum. This observation
explains the role of local ground rings. For a general ring,
different pivots may be needed on different pieces of its
spectrum.
\end{rem}

\subsection{A triangular substitution lemma}

We record the exact form of substitution used later. For
background on this operation in tensor rank see \cite{bcs,lm}.
Let $E_i=L_i\oplus H_i$ for $1\le i\le3$, with both summands
free. Write $h_i=\rk_B H_i$ for the module rank. Suppose
\begin{equation}\label{tri}
 S=S_0+\sum_{i=1}^3 S_i,\qquad
 S_0\in\bigotimes_j L_j,\qquad
 S_i\in H_i\tens\bigotimes_{j\ne i}L_j,
\end{equation}
where the order of the factors is understood. The notation
says that each coefficient with two or more high indices is
zero. Assume that the $h_i$ slices of $S_i$ on a basis of
$H_i$ are linearly independent in every residue field. For
fixed linear maps $p_i:L_i\to U_i$ suppose also that
\begin{equation}\label{rectangle}
 \left(\id_{H_i}\tens\bigotimes_{j\ne i}p_j\right)S_i=0
                  \quad(1\le i\le3).
\end{equation}
Put $S'=(p_1\tens p_2\tens p_3)S_0$.

\begin{lem}[Substitution on a cover]\label{sub}
Every list for $S$ over a local base has at least
$h_1+h_2+h_3$ terms. A list of that length plus $k$ gives
a list of length $k$ for $S'$. These transformations are
regular on an open cover of the list scheme. Their pivot
sets for the three slots are disjoint.
\end{lem}

\begin{proof}
Consider a list over a local ring $B$ with maximal ideal
$\mx$. Project the first factors to $H_1$. Modulo $\mx$
these vectors must span the high space. Otherwise a nonzero
functional on that space vanishing on all of them gives a
nontrivial relation among the high slices. A spanning minor
over $B/\mx$ lifts to a unit minor over $B$. Choose its
$h_1$ labels. Denote the matrices of their first-factor
coordinates by $L$ on the low space and $H$ on the high
space, with a column per label. Apply
\begin{equation}\label{pivot}
          \pi_1(l+v)=l-LH^{-1}v
                 \qquad(l\in L_1,\ v\in H_1).
\end{equation}
This is the identity on $L_1$ and kills the
chosen columns. Some additional
terms may also vanish. We delete only the chosen labels.

In the remaining tensor, $S_2$ and $S_3$ are unchanged,
since their first slots belong to $L_1$. The correction
arising from $S_1$ now uses only low slots. Thus the
high slices in the second slot are still independent
modulo $\mx$. Choose $h_2$ labels among the remaining
terms and apply the corresponding map in the second
slot. The same reasoning then works in the third slot.
Each choice requires at least as many remaining labels
as the high rank. This proves the length assertion.

After all three corrections apply $p_i$ in each low
space. The image of $S_i$ under the composite is zero
by \eqref{rectangle}, because all slots other than $i$
were low to begin with. The image of $S_0$ is $S'$.
Every surviving term is a product, possibly zero.

For a fixed sequence of pivot sets the maps
\eqref{pivot} and the restrictions are regular wherever
the three required determinants are units. The high
coordinates of a surviving label in a later slot have
not been changed. Thus the determinants can be read
on the original list. These opens cover by the residue
field argument. The identity in the target follows
in the coordinate ring on each open from
\eqref{tri}--\eqref{rectangle}.
\end{proof}

\begin{rem}\label{projectiveremark}
The map in \eqref{pivot} depends only on the lines of
the pivot factors whenever these factors generate free
lines. Indeed multiplying the columns by units replaces
$L,H$ by $LD,HD$ for the same invertible diagonal
matrix $D$, leaving $LH^{-1}$ fixed. This invariance will
be used for lists recorded without their individual
factor scales.
\end{rem}

Two different high spaces will occur in succession. In the
first application $p_i$ discards the unit coordinate.
In the second application each $p_i$ selects a different
one of three variable blocks. These restrictions explain
why arbitrary corrections made at a pivot do not alter the
tensor we want to recover.

\section{The graded algebra of a cubic}\label{goren}

\subsection{From a trilinear form to multiplication}

Let $X$ be free of rank $n>0$ over $B$. Consider a cubic
$F\in\Sym^3 X^\vee$ with the property that the map
\begin{equation}\label{contraction}
  X\tens X\longrightarrow X^\vee,\qquad
        x\tens x'\longmapsto T_F(x,x',-)
\end{equation}
is onto. Over a field this is equivalent by transposition
to injectivity of $x\mapsto T_F(x,-,-)$, the usual
concision hypothesis. Surjectivity is preserved by any
change of the base ring.

On the graded module
\[
                A_F=B\oplus X\oplus X^\vee\oplus B\omega
\]
in degrees $0,1,2,3$, let $1\in B$ be a unit and define
the products of positive degrees by
\begin{equation}\label{table}
       xx'=T_F(x,x',-),\qquad
       x\phi=\phi x=\phi(x)\omega .
\end{equation}
All products of homogeneous elements of total degree
above three vanish.

\begin{prop}\label{algebra}
This defines a standard graded commutative associative
algebra. Projection $\epsilon$ to the coefficient of
$\omega$ induces a perfect pairing
$\langle u,v\rangle=\epsilon(uv)$ with a constant permutation
matrix in the displayed bases. The field fibres are local
Gorenstein of socle degree three.
\end{prop}

\begin{proof}
Commutativity follows from symmetry of $T_F$. The only
associativity test on three homogeneous positive inputs
which can give a nonzero product has all of them in $X$.
The two products are $T_F(x,x',x'')\omega$ in either
order. The unit deals with the remaining tests. By
\eqref{contraction} the degree-one component generates
the degree-two component, and its products with the latter
generate the top degree. This proves standard grading.

For elements $u=(\alpha,x,\phi,z)$ and
$v=(\beta,y,\psi,w)$, where the last coordinates multiply
$\omega$, the pairing is
\[
             \alpha w+\beta z+\psi(x)+\phi(y).
\]
This proves the matrix assertion over $B$. Over a field
the ideal of positive degrees is nilpotent with residue
field the ground field. It is therefore the unique
maximal ideal. An element annihilating this ideal pairs
to zero with it. Its orthogonal complement consists exactly
of the top degree, and the top degree annihilates the
ideal. Thus the socle has dimension one, as required by
the Artin local Gorenstein criterion.
\end{proof}

No claim that the total ring is Artin is needed when $B$
is a general local base. For example, when $B$ is a power
series ring, the positive ideal is still nilpotent, whereas
the maximal ideal also contains the parameter of the base.

\subsection{Three forms attached to the same product}

Let $J:A_F\to A_F^\vee$ be the pairing isomorphism.
The image of the multiplication tensor by $\id\tens\id\tens J$
is the trilinear form $\tau_{A_F}$. Indeed
\[
             J(\mu_{A_F}(u,v))(w)=\epsilon(uvw).
\]
It is symmetric by associativity and commutativity. The
diagonal cubic is
\begin{equation}\label{diag}
           G(\alpha,x,\phi,z)=F(x)+6\alpha\phi(x)+3\alpha^2 z.
\end{equation}
To verify the coefficients, a product contributing to the
top degree has degree pattern $(1,1,1)$, $(0,1,2)$ or
$(0,0,3)$. The last two patterns have six and three
distinct arrangements. Formula \eqref{polar} identifies
$T_G$ with $\tau_{A_F}$ over the base ring.

In coordinates, $G$ is a cubic in $2n+2$ variables
whereas $F$ is a cubic in $n$. Confusing these two
forms would omit the contribution of the unit. In
particular the Waring rank relevant to full unital
multiplication is that of $G$.

\begin{thm}[The unit contribution]\label{sandwich}
Let $B$ be a local $\base$-algebra and assume
\eqref{contraction}. Then
\begin{align}
 \rk(T_F)+3(n+1)&\leq\rk(\mu_{A_F})\leq\sr(\mu_{A_F})\nonumber\\
      &\leq\wr(G)\leq\wr(F)+3(n+1).\label{sand}
\end{align}
In particular, whenever the ordinary and weighted ranks
of $F$ agree, all three middle costs coincide.
\end{thm}

\begin{proof}[Proof of the lower bound]
In each slot of $T_G$ let $L$ consist of the coordinate
forms on $(\alpha,x)$ and $H$ the coordinate forms on
$(\phi,z)$. Write $x_i$ for the coordinates in a basis
of $X$, and $\phi_i$ for the coordinates in the dual basis.
The high slices on the other two slots are
\[
       \alpha\tens\alpha,\qquad
       \alpha\tens x_i+x_i\tens\alpha \quad (1\le i\le n).
\]
They have respective unit entries in the positions
$(\alpha,\alpha)$ and $(\alpha,x_i)$, with zero there
in every other one of these slices. They are independent
in every fibre. No coefficient has two high slots.
Discarding $\alpha$ after elimination kills every high
correction, so Lemma~\ref{sub} leaves $T_F$ with
$3(n+1)$ fewer terms. The fixed pairing transports
this statement to arbitrary multiplication algorithms.
\end{proof}

The two intermediate inequalities follow by forgetting
conditions on the terms. To prove the last inequality
we will insert the unit contributions directly into a
Waring list.

\begin{lem}[Choosing a basis from the list]\label{basischoose}
Suppose $F=\sum_{j=1}^q\lambda_j\ell_j^3$ over a local
base satisfying \eqref{contraction}. There are $n$ labels
whose $\ell_j$ form a basis of $X^\vee$ and whose
weights are units.
\end{lem}

\begin{proof}
Modulo the maximal ideal the image of the contraction
is contained in the span of the $\ell_j$ whose weights
remain nonzero. These therefore span the full dual.
Lift a basis among them using the unit determinant test.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{sandwich}]
Number the selected labels $1,\dots,n$. For the basis
$\ell_1,\ldots,\ell_n$ let $v_i\in X$ be the dual
vectors and put $y_i(\phi)=\phi(v_i)$. Thus
\begin{equation}\label{evaluation}
                    \phi(x)=\sum_{i=1}^n y_i(\phi)\ell_i(x).
\end{equation}
For one selected term write $\ell,y,\lambda$ without
subscripts and set
\[
            u=\frac{2\lambda}{3},\qquad v=-\frac u4,
                      \qquad t=\frac1{2u}.
\]
These three scalars are units. The following identity
expresses the required contribution as four weighted cubes.
\begin{align}
 u\big((\ell+t\alpha+y)^3+(\ell-t\alpha-y)^3\big)
   &+v\big((\ell+2y)^3+(\ell-2y)^3\big)\nonumber\\
     &=\lambda\ell^3+6\alpha\ell y+6ut^2\alpha^2\ell .
 \label{four}
\end{align}
Indeed the coefficient of $\ell^3$ is $2(u+v)=\lambda$,
that of $\ell y^2$ is $6(u+4v)=0$, and the cross term
has coefficient $12ut=6$. All remaining terms come
from the square of $t\alpha$.

Apply \eqref{four} to all the selected labels, leaving
every other cube untouched. By \eqref{evaluation} the
remaining difference from $G$ is $3\alpha^2 z'$ where
\[
                z'=z-\sum_{i=1}^n2u_i t_i^2\ell_i .
\]
Use the additional three cubes
\begin{equation}\label{last}
          3\alpha^2 z'=
           \frac12\big((z'+\alpha)^3+(z'-\alpha)^3\big)-(z')^3 .
\end{equation}
The replacement of each of $n$ terms by four adds
$3n$ terms. Formula \eqref{last} brings the total
increase to $3(n+1)$.
\end{proof}

\subsection{An inverse with specified representatives}

For the numerical equality alone it is enough that the
projection in Lemma~\ref{sub} leaves some list for $T_F$.
To encode families of algorithms it helps to recover the
original list. We do this without choosing a basis at a new
point in the parameter space.

Fix the selected labels in Lemma~\ref{basischoose} and
work where the determinant of their forms and all their
weights are units. Replacing these terms by \eqref{four}
and adding \eqref{last} is a regular map on this open.
In each group of four use the order of signs displayed
in \eqref{four}. Give each cube the ordinary factors
$(\lambda'\ell',\ell',\ell')$, using its own weight
$\lambda'$ and form $\ell'$.

\begin{prop}\label{recover}
In group $i$ take its first, second and third labels as
pivots in slots one, two and three respectively. Take
the three labels of \eqref{last} in the same manner.
These pivots are valid on the entire indicated open.
Upon restriction to $X$ the surviving factors in group
$i$ are
\[
                    (3v_i'\ell_i,-\ell_i,2\ell_i),
             \qquad v_i'=-\lambda_i/6.
\]
A fixed rescaling of product one restores the original
representatives $(\lambda_i\ell_i,\ell_i,\ell_i)$.
All unselected terms are unchanged.
\end{prop}

\begin{proof}
The high part of each group direction is a unit multiple
of $y_i$. In the last group the high part is $z$.
These form a basis of the high space and their respective
labels in the three steps are disjoint. The presence of
low components in $z'$ does not interfere with the
pivot for a vector whose high part lies in the span of
the $y_i$.

Suppressing $i$, the last surviving term in \eqref{four}
has direction $\ell-2y$. In the first mode the projection
annihilates $\ell+t\alpha+y$. Its value on $\ell-2y$
is $3\ell+2t\alpha$, then $3\ell$ after dropping $\alpha$.
The weight $v=-\lambda/6$ in this slot gives the first
factor stated in the proposition. In the second mode the
projection annihilates $\ell-t\alpha-y$, so the surviving
direction maps to $-\ell+2t\alpha$. In the third mode the
projection annihilates $\ell+2y$, giving $2\ell$ on the
survivor. These computations are identities in the
coefficient ring. The rescaling factors
\[
                           -2,\quad -1,\quad 1/2
\]
have product one and give the desired representatives.
The last group has no surviving term, and every
unselected term belongs to the low space in all slots.
\end{proof}

The pivot projection need not take an arbitrary Waring
algorithm back to a Waring algorithm. Proposition~\ref{recover}
only concerns the image of the displayed encoding.
The lower bound on general lists uses ordinary rank for
precisely this reason.

\section{Encoding a rectangular tensor by a cubic}\label{cubic}

\subsection{Quadrics on three blocks}

Let $Q_1,Q_2,Q_3$ have ranks $a,b,c$ respectively, with
fixed bases, and put $Q=Q_1\oplus Q_2\oplus Q_3$. Write
$x=(x^{(1)},x^{(2)},x^{(3)})\in Q$. In $\Sym^2 Q^\vee$
consider
\[
             V=\bigoplus_{i=1}^3\Sym^2 Q_i^\vee .
\]
Choose the following $h$ forms $p_j\in Q^\vee$.
First list all $m$ coordinate forms. Then within each
block list the sums of each pair of distinct coordinate
forms. The $p_j^2$ form a basis of $V$. Indeed for
coordinate forms $e,e'$ from the same block
\begin{equation}\label{pairs}
             ee'=\frac12((e+e')^2-e^2-(e')^2).
\end{equation}
The coefficient matrix in monomial coordinates is
triangular after arranging the pair sums in the order
of the corresponding off-diagonal monomials. Its
diagonal entries are ones and twos.

Let $J\subset\Sym^3 Q^\vee$ be spanned by the monomials
with at least two factors from the same block. Its
complementary coordinate subspace is
$Q_1^\vee\tens Q_2^\vee\tens Q_3^\vee$, using polynomial
multiplication to identify the tensor product with
its image.

\begin{lem}\label{split}
The map $(Q^\vee)^h\to J$ given by
\[
                 (b_j)_j\longmapsto \sum_j b_jp_j^2
\]
has a fixed linear right inverse over $\base$.
\end{lem}

\begin{proof}
For each monomial of $J$ choose a pair of factors in
one block. Expand their product by \eqref{pairs} or
use their square if they agree. Multiply by the third
factor. These prescriptions on the ordered monomial
basis extend linearly and define a right inverse.
\end{proof}

Adjoin $h$ variables $w_j$ and take
$X=Q\oplus B^h$, of rank $n$. Define
\begin{equation}\label{FT}
        F_T(x,w)=6T(x^{(1)},x^{(2)},x^{(3)})
                             +\sum_{j=1}^h w_jp_j(x)^2 .
\end{equation}
Here the notation $T(x^{(1)},x^{(2)},x^{(3)})$ denotes
ordinary evaluation of the input trilinear form. The
factor six makes the restriction of $T_{F_T}$ to
$Q_1\times Q_2\times Q_3$ equal to $T$.

\begin{lem}\label{surj}
The contraction \eqref{contraction} for $F_T$ is
surjective over every $\base$-algebra.
\end{lem}

\begin{proof}
Write $e_j^w$ for the basis vector in a $w$ direction.
For $v\in Q$ one has
\[
                 T_{F_T}(e_j^w,v,-)=\tfrac13 p_j(v)p_j .
\]
Taking the coordinate squares gives every original
coordinate form in the image. Restrict next to pairs
of basis vectors of $Q$ from the same block. The $T$
part vanishes on these pairs and the rest gives the
linear forms
\[
          \tfrac13\sum_j p_j(v)p_j(v')w_j.
\]
For distinct coordinate vectors of one block only their
pair sum contributes. We obtain the $w_j$ for pair sums,
then all the others by using equal coordinate vectors
and subtracting the known terms. All divisions are by
units in $\base$.
\end{proof}

Over a field the cubic \eqref{FT} is absolutely irreducible.
Indeed as a polynomial in the $w$ variables it has degree
one. In a nontrivial factorization one factor would depend
only on the $x$ variables and divide all $p_j^2$. The
coordinate squares have no common nonconstant divisor,
also after a field extension.

\subsection{Lower bound by the transversal rectangle}

Use the decomposition of $X^\vee$ into the coordinate
forms on $x$ and the forms on $w$, declaring the latter
to be the high space. Every high slice in $T_{F_T}$ has
the form
\[
                       \tfrac13 p_j\tens p_j.
\]
These are independent by the square basis and polarization.
There are no double high terms. Let $p_i'$ be restriction
of the low coordinate forms to $Q_i$ for $i=1,2,3$.
Every $p_j$ is supported on one block, so its restrictions
to two different blocks cannot both be nonzero. Thus
the projections $p'_i$ satisfy \eqref{rectangle}.

\begin{prop}\label{cublow}
Every ordinary list for $T_{F_T}$ over a local base
contains at least $3h$ terms, and reduction on a suitable
pivot open leaves an ordinary list for $T$ with $3h$
fewer terms.
\end{prop}

\begin{proof}
The preceding observations verify all hypotheses of
Lemma~\ref{sub}. The zeroth component in \eqref{tri}
is the polarization of the term $6T$. Its restriction
to the ordered three blocks is $T$.
\end{proof}

The restriction to different blocks is essential here.
If every low mode were retained, the corrections made
during substitution could change the tensor on the low
space. This is why the construction uses a rectangle on
which all these corrections vanish independently of
the chosen algorithm.

\subsection{A polynomial section over the base ring}

Given the ordered input list
\[
       T=\sum_{i=1}^r f_i\tens g_i\tens k_i,
\]
regard its factors as forms on the respective summands
of $Q$. Put $s_i=f_i+g_i+k_i$. The cubic
\begin{equation}\label{error}
        E=6T(x^{(1)},x^{(2)},x^{(3)})-\sum_{i=1}^r s_i^3
\end{equation}
belongs to $J$. Indeed the only terms of $s_i^3$ using
one variable from each block are $6f_i g_i k_i$. Apply
the splitting of Lemma~\ref{split} to obtain $b_j$ with
$E=\sum_j b_j p_j^2$. Define $L_j=w_j+b_j$.
Then
\[
                 F_T=\sum_i s_i^3+\sum_j L_jp_j^2 .
\]
The second sum is encoded by the identity
\begin{equation}\label{three}
            Lp^2=-\frac13 L^3
                        +\frac16(L+p)^3+\frac16(L-p)^3.
\end{equation}
For later use we keep this order of the three cubes.
In particular every listed direction in a group has
the same $w$ component, and all three weights are
fixed units. The choice works even in characteristic
five. No choice of three distinct nonzero interpolation
nodes in the base field is required.

\begin{prop}\label{cubinverse}
The encoding into $\cW_{3h+r}(F_T)$ defined by
\eqref{error}--\eqref{three} is polynomial in the input
list. With the weight in slot one, the decoder of
Proposition~\ref{cublow} using label $i$ in every
three-term group for slot $i$ is defined on its whole
image and returns the initial list of factors.
\end{prop}

\begin{proof}
The splitting is fixed and linear, so all three-term
groups are polynomial in the starting forms. At each
stage the chosen high projections give a diagonal
matrix of units on the $w$ coordinates. All $3h$
auxiliary labels are removed, and the remaining
directions $s_i$ are low in all three slots. Their
ordered restrictions are exactly $f_i,g_i,k_i$,
even if some of those factors vanish.
\end{proof}

It follows already that
\begin{equation}\label{cubrank}
          \rk(T_{F_T})=\wr(F_T)=3h+\rk(T)
\end{equation}
over a local $\base$-algebra. The ordinary lower bound
uses the independent slices, and the upper bound uses
weighted cubes. For our purposes we also need a basis
which stays fixed by labels as the original list varies.

\begin{lem}\label{fixedbasis}
Among the auxiliary labels of the polynomial encoding
there are $n$ directions forming a basis with constant
unit determinant. The weights on those labels are fixed
units.
\end{lem}

\begin{proof}
Use every first label $L_j$ and the second label $L_j+p_j$
for $1\le j\le m$. Subtracting the corresponding first
labels produces the $m$ coordinate forms on $Q$.
Together with the $L_j$ these form a basis by a block
triangular matrix with identity diagonal blocks, up to
the order of the basis vectors. The weights are given
in \eqref{three}.
\end{proof}

In particular the dual vectors in \eqref{evaluation}
are polynomial functions of the input. Inverting a
matrix by cofactors only divides by a constant unit
in this case.

\section{The exact formula and its scope}\label{exact}

\begin{proof}[Proof of Theorem~\ref{A}]
Take $A_T=A_{F_T}$ in \eqref{table}, with the cubic in
\eqref{FT}. Lemma~\ref{surj} and Proposition~\ref{algebra}
give the algebra assertions. Polarization is linear
in the coefficients of $F_T$. The part of the table
coming from the unit and the evaluation pairing is
constant. Thus every entry depends affinely on $T$.

Apply Theorem~\ref{sandwich} with the equality of
the two ranks in \eqref{cubrank}. The fixed costs
are $3h$ and $3(n+1)$, giving \eqref{mainid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Encode by \eqref{three} and use the labels of
Lemma~\ref{fixedbasis} in \eqref{four}. Add
\eqref{last}. All inverse scalars are constants,
and the inverse basis matrix is polynomial.
The composite gives $D+r$ weighted cubes.

To decode an ordinary algorithm, identify the output
by $J$ and use the substitution for $G$ to obtain
$3h+r$ terms for $T_{F_T}$. For each such open take
the inverse images of the opens from Proposition~\ref{cublow}.
Since each family covers its target, these inverse
images cover the original algorithm scheme.

On the image of the polynomial encoding the prescribed
pivots of Proposition~\ref{recover} are available.
Order the surviving terms by their original labels
and apply its constant rescalings to the survivors of
the four-term groups. This is a regular operation on
the entire specified pivot open, also for arbitrary lists
outside the image. It does not change the sum of the
terms. On the image we have recovered precisely the
ordinary representatives used in Proposition~\ref{cubinverse},
so its prescribed pivots give a regular left inverse.
All identities were proved in coordinate rings, giving
the relative assertion and its compatibility with
base change.
\end{proof}

\subsection{Further consequences of the formula}

For a fixed base field $K$, changing $T$ to $T'$ in
the same format changes any of the three costs by
$\rk(T')-\rk(T)$. Similarly, let $B\to B'$ be a
homomorphism of local $\base$-algebras and let
$T'=T\otimes_B B'$. Then
\begin{equation}\label{drops}
 \rk_B(\mu_{A_T})-\rk_{B'}(\mu_{A_{T'}})
                         =\rk_B(T)-\rk_{B'}(T').
\end{equation}
This equality does not require either flatness or
injectivity. In particular the change in cost on a
nilpotent thickening is the same as the change for
the original array.

\begin{ex}[A scalar input]\label{scalar}
Take $a=b=c=1$, so $m=h=3$, $n=6$ and $D=30$.
The cubic in the first layer is
\[
           6t x_1x_2x_3+w_1x_1^2+w_2x_2^2+w_3x_3^2 .
\]
The algebra has dimension $14$ over a field. All costs
are $30$ at $t=0$ and $31$ for $t\ne0$.
Over $B=K[\eta]/(\eta^2)$ the value at $t=\eta$
is still $31$. Indeed the tensor with its single
coefficient $\eta$ has a one-term expression and is
nonzero. The value $30$ in the residue field therefore
cannot certify the smaller cost upstairs.
\end{ex}

\begin{ex}[Field dependence in a fixed table]
Over $\R$ take the two matrix slices
\[
            I_2,\qquad \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Their real span has no nonzero rank-one matrix, since
the determinant is a sum of two squares. A list of
two terms would give a rank-one basis of that span.
Three terms suffice by the real multiplication formula
for complex numbers. Explicitly, for pairs $(x,y)$ and
$(u,v)$ use $xu,yv,(x+y)(u+v)$ to recover
$xu-yv,xv+yu$. Taking slices along the first input of
this multiplication gives the indicated two matrices
up to transpose. Over $\C$ the span has a basis
$I_2\pm i\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
of rank-one matrices. Thus \eqref{drops} gives a drop
of one in all three costs for the same algebra.
\end{ex}

\begin{rem}[Finite products of local bases]
For $B=\prod_{i=1}^u B_i$ a finite product of local
$\base$-algebras, the minimum length of any of the
lists in this paper is the maximum of the minimum
lengths over the factors. Projection gives the lower
bound and padding with zeros followed by coordinatewise
assembly gives the upper bound. Thus \eqref{mainid}
and \eqref{test} also hold for these rings. For a
general base we retain the polynomial encoding and
the open cover. Local choices of decoders do not by
themselves provide a global product list.
\end{rem}

\section{Affine witnesses in a space of matrices}\label{matrix}

We next construct the initial array for Theorem~\ref{C}.
We give details over the integral base because the use of
a field-only point test here would lose the assertion
about local rings. We will also need the actual matrices
for the growth estimates.

\subsection{Preparing the equations}

Put $R=\base[t_1,\dots,t_s]$. Let $P$ be an affine
scheme of finite presentation over $R$. Choose variables
and a finite list of defining equations. Insert a fresh
variable $\tau_j$ for each $t_j$, with the single defining
equation $\tau_j-t_j=0$. Within the remaining equations
use only the variables $\tau_j$ for parameters.
Successive applications of the relations
\begin{equation}\label{gates}
 u=v+w,\quad u=vw,\quad u=cv,\quad u=c
                     \qquad(c\in\base)
\end{equation}
allow all equations to be written in degree at most two.
For example a monomial with a large positive exponent
can be computed by repeated squaring followed by
multiplication of the requisite powers.

Here every auxiliary variable other than the original
witnesses is defined by an equation with leading coefficient
one in that variable, using previously available variables.
Eliminating these definitions in reverse order recovers
the original coordinate algebra over $R$. We retain the
equations testing the required outputs. Thus this process
preserves the scheme itself, including its nilpotent
structure. In the construction below the full list of
variables, including gate values, will be called the
\emph{prepared tuple}.

Use two copies $x_1,\dots,x_u$ and $y_1,\dots,y_u$ of
the prepared tuple with the equations $x_j=y_j$. In
each quadratic product put the first factor in the
$x$ copy and the second in the $y$ copy. Homogenize
separately by $x_0,y_0$, with both coordinates made
one on the affine chart. For instance a multiplication
gate gives a bilinear equation
\[
               x_i y_0-x_j y_k=0,
\]
and an equality of copies gives $x_i y_0-x_0 y_i=0$.
Denote the full list of bilinear equations by
\begin{equation}\label{bilins}
                f_i(x,y)=0,\qquad 1\le i\le e .
\end{equation}
Here $x,y$ include the initial coordinates. The affine
scheme of \eqref{bilins} on $x_0=y_0=1$ is isomorphic
to $P$ over $R$. Each parameter $t_j$ appears only
in the coefficient of $x_0y_0$ of one equation,
with coefficient $-1$, and those equations are
distinct. We can add an equation with zero left side
to ensure $e\ge1$.

For use over other coefficient rings, the entire construction
of Theorem~\ref{C} can start over an arbitrary fixed
$\base$-algebra $R_0$, replacing $\base$ by $R_0$ in
the equations. The auxiliary bases will use invertible
minors already equal to units over $\base$ or to one
up to sign, even in the presence of the extra coefficients.

\subsection{The matrix space}

Enlarge the row variables of the product matrix by
$A_i,C_i$ and the column variables by $B_i,D_i$,
one of each kind for every equation. In this section
the capital letters are labels of coordinates. The
respective matrix dimensions are both
\[
                           b_0=u+1+2e .
\]
A linear equation on matrices can be specified by
its value on a product matrix, since evaluation on
the matrix units recovers every coefficient. Define
a matrix submodule $U(t)$ by the following linear
equations written on products.
\begin{equation}\label{matrixeq}
 A_i y_0=0,\qquad x_0 D_i=0,\qquad
          f_i(x,y)+A_i B_i+C_i D_i=0
                   \quad (1\le i\le e).
\end{equation}
For a general matrix $M$ the expression $A_i B_i$
thus means $M_{A_i B_i}$, without any implied
factorization of $M$.

Let $H=U(t)\cap\{M_{00}=0\}$. The module $H$ has
constant defining coefficients. The equations for
$U(t)$ have distinct unit pivots at the positions
$A_i 0$, $0D_i$ and $A_i B_i$. Setting the entry $00$
to zero gives one further independent pivot. This
proves that $U(t)$ and $H$ are free direct summands,
of ranks
\[
                     r=b_0^2-3e,\qquad r-1,
\]
and the equations commute with arbitrary changes
of the base. The explicit rank-one basis of $H$ is the
feature that will let us keep the length exact.

\begin{lem}[A constant product basis]\label{constantbasis}
There is a basis $H_1,\ldots,H_{r-1}$ of $H$ consisting
of products of constant row and column vectors.
The coefficients of any member in that basis are
obtained by a fixed linear map on the ambient matrix
space.
\end{lem}

\begin{proof}
Call a row or column label original if it lies in
$\{0,\dots,u\}$. Use all matrix units involving at
least one new label except for the positions
\begin{equation}\label{specialentries}
                A_i0,\quad 0D_i,\quad A_iB_i,\quad C_iD_i .
\end{equation}
Each chosen unit satisfies the equations of $H$.
Also use the $e$ products
\begin{equation}\label{differences}
                 (e_{A_i}+e_{C_i})(e_{B_i}-e_{D_i})^t
\end{equation}
where the symbols $e_\bullet$ denote standard coordinate
vectors in the appropriate spaces. Modulo the allowed
matrix units these products give the differences
$E_{A_i B_i}-E_{C_i D_i}$. The matrices so far form a
basis of the kernel in $H$ of restriction to the
original rows and columns. Indeed the equations there
make the first two special entries zero and the last
two opposite in each group.

Now take an original position $(j,k)\ne(0,0)$.
Start with $x=e_j,y=e_k$. Put
$f_i^*=f_i(e_j,e_k)$, independent of the parameters.
Use all the following auxiliary values in the same
product for $i=1,\ldots,e$.
\[
\begin{array}{c|rrrr}
 &A_i&B_i&C_i&D_i\\ \hline
 k\ne0 &1&-f_i^*&0&0\\
 k=0,\ j\ne0 &0&0&1&-f_i^*
\end{array}
\]
In the first row $y_0=0$, and in the second row
$x_0=0$. Thus all three equations of \eqref{matrixeq}
hold for every index. The entry $00$ vanishes and
the original submatrix is $E_{jk}$. These products
lift the full unit basis of the original block with
entry $00$ removed.

The asserted basis is the union of the two lists.
To read the coefficients first use the original
entries and subtract the corresponding lifts.
Then use the $A_iB_i$ entries to subtract
\eqref{differences}, and finally read the allowed
matrix units. This prescription is linear, independent
of $t$, and makes sense even for an ambient matrix
before imposing the equations.
\end{proof}

Let
\begin{equation}\label{Pstar}
 g_i=-f_i(e_0,e_0),\qquad
 P_* = E_{00}+\sum_i g_i E_{A_i B_i}.
\end{equation}
We have $P_*\in U(t)$ and $(P_*)_{00}=1$, hence
\[
                  U(t)=H\oplus R P_* .
\]
Use $r$ slices $H_1,\dots,H_{r-1},P_*$ in this order
as a three-way array $S(t)$ of format $(r,b_0,b_0)$.
Each slice except the last is a fixed product matrix.
Each $t_j$ appears with coefficient one in just one
entry of the last slice, at a position $A_i B_i$
particular to $j$.

\subsection{Equality in the slice lower bound}

Fix a local $\base$-algebra $B$ and $t\in B^s$.
The array $S(t)$ cannot be expressed by fewer than
$r$ products. Reducing a hypothetical shorter list
modulo the maximal ideal would contradict the
independence of the slices over the residue field.
Suppose an expression of length $r$ is given, say
\begin{equation}\label{smatrix}
                S(t)=\sum_{\nu=1}^r c_\nu\tens u_\nu\tens v_\nu .
\end{equation}
Let $C$ be the $r$ by $r$ matrix with columns $c_\nu$.
We regard the list of slices as a column of matrices.
Equation \eqref{smatrix} then expresses this column
as $C$ times the column of products $u_\nu v_\nu^t$.

\begin{lem}\label{readmatrix}
The product matrices of \eqref{smatrix} form a basis
of $U(t)_B$. One of them has a unit $00$ entry.
Every such product gives a point of $P_t(B)$ after
normalizing its two initial coordinates.
\end{lem}

\begin{proof}
The independence of the slices over the residue field
forces $C$ to be invertible there, hence over $B$.
Its inverse expresses each product as a combination
of the slices and the two lists are bases of the
same submodule. The $00$ entries of the products
generate the unit ideal since they express the entry
$1$ of $P_*$. At least one is a unit because $B$
is local.

Write $u,v$ for one such pair of vectors. Both
$u_0$ and $v_0$ are units, and dividing them out of
the respective vectors leaves a product in $U(t)_B$.
In the new coordinates $x_0=y_0=1$. The first two
equations of \eqref{matrixeq} force $A_i=D_i=0$
for every $i$. The last equation now reads
$f_i(x,y)=0$. This gives the required tuple over
$B$, including the equality of the two copies.
\end{proof}

Conversely a prepared tuple gives a normalized product
$M$ in $U(t)$ by setting all four kinds of auxiliary
coordinates to zero. Then $P_*-M\in H$, so write
\[
                   P_*-M=\sum_{\nu<r}d_\nu H_\nu .
\]
With $H_\nu=u_\nu v_\nu^t$ in the chosen constant
factorizations and $M=u v^t$, use the list
\begin{equation}\label{sectionM}
 \sum_{\nu<r}(e_\nu+d_\nu e_r)\tens u_\nu\tens v_\nu
                              +e_r\tens u\tens v.
\end{equation}
Here $e_\nu$ now range over the first factor of dimension
$r$. This list gives $S(t)$ by construction. The $d_\nu$
are regular on $P$ by Lemma~\ref{constantbasis}.

On the scheme of length-$r$ expressions for $S(t)$
the determinant of $C$ is a unit. It is nonzero in
every residue field by the slice argument. On the
open where $u_{\nu,0}v_{\nu,0}$ is invertible the
normalization just used is a morphism to $P$. These
opens cover the list scheme. The image of
\eqref{sectionM} lies in the open for the final label,
with both normalizing coordinates already one. In
particular the decoder on that open is a left inverse
over the full parameter scheme.

\subsection{An extra term for every parameter}

We still need a length upper bound independent of
solubility. This must also work over a residue field
too small to allow a generic choice of matrices.

\begin{lem}\label{fallback}
There is a list of $r+1$ products for $S(t)$ polynomial
in the parameters. It has bounded mass over the real
or complex unit polydisc.
\end{lem}

\begin{proof}
Use the product
\[
                M_*=\left(e_0+\sum_i e_{A_i}\right)
                     \left(e_0+\sum_i g_i e_{B_i}\right)^t .
\]
Modulo $H$ this is $P_*+D_*$, where
\[
                       D_*=\left(\sum_i e_{A_i}\right)e_0^t .
\]
Indeed the entry $00$ and the entries $A_iB_i$ are
as in $P_*$, the $A_i0$ entries are precisely $D_*$,
and all other new entries are allowed units in the
proof of Lemma~\ref{constantbasis}. Thus
$P_*-M_*+D_*$ belongs to $H$. Use its coordinates
in that basis exactly as in \eqref{sectionM}, and
use the two additional terms $e_r\tens M_*$ and
$-e_r\tens D_*$ with the indicated product
factorizations. This proves the assertion by polynomial
operations. Boundedness follows by compactness.
\end{proof}

\begin{prop}\label{matrixresult}
The array $S(t)$ satisfies
\[
                    \rk_B(S(t))=r+\one_{\{P_t(B)=\varnothing\}}
\]
for all local $\base$-algebras $B$. The list scheme
of length $r$ admits a regular section from $P$ with
a left inverse on one open containing its image,
and decoders on an open cover.
\end{prop}

\begin{proof}
The lower bound and equivalence at length $r$ are
Lemma~\ref{readmatrix} and \eqref{sectionM}. The
remaining case follows from Lemma~\ref{fallback}.
The morphisms were given after \eqref{sectionM}.
\end{proof}

\subsection{A distinction from degeneration}

Over a field let $\xi$ be a new indeterminate. The
formula in Lemma~\ref{fallback} also gives a direct
degeneration of the matrix-slice array. Replace $M_*$
by
\[
     M(\xi)=\left(e_0+\xi\sum_i e_{A_i}\right)
             \left(e_0+\xi^{-1}\sum_i g_i e_{B_i}\right)^t .
\]
Then $M(\xi)\equiv P_*+\xi D_*$ modulo $H$.
Adding $\xi D_*$ to the last slice gives rank $r$
over the rational function field in $\xi$, with
a limit equal to $S(t)$. A flattening minor of size
$r$ remains nonzero at $\xi=0$. Thus the matrix-slice
array has border rank $r$ in the algebraic closure,
even when the relevant affine scheme has no geometric
point.

This observation clarifies why the substitution in the
proof of Theorem~\ref{A} works with actual lists.
A unit minor on a punctured parameter disc may cease
to be a unit at the limit. The degeneration just given
does not imply an ordinary list of length $r$ over the
power series ring. Proposition~\ref{matrixresult} tests
the latter question by points over that ring.

\section{One structure constant per parameter}\label{oneentry}

The matrix construction has the desired sparsity in the
input array. Passing directly through \eqref{FT} could
replicate a varying coefficient in several products.
We now arrange that it affects only one square.
The choice of which matrices to vary in \eqref{Pstar}
was made for this step.

\subsection{Simultaneous changes of coordinates}

Let $S(t)=S(0)+\sum_{j=1}^s t_j E_j$ be the array of
Proposition~\ref{matrixresult}. Each $E_j$ is a
coordinate product. Denote the corresponding three
coordinate forms by $u,v_j,k_j$. The first form $u$
is common and records the last slice. The $v_j$ lie in
distinct coordinates of the second block and the $k_j$
in distinct coordinates of the third block. In this
section use $x$ for all three original blocks and $w$
for the auxiliary block of \eqref{FT}. Put
\[
             \ell_j=u+v_j+k_j,\qquad
             F'(t)=F_{S(0)}+\sum_{j=1}^s t_j\ell_j^3 .
\]

\begin{lem}\label{shear}
There is a linear change of the $(x,w)$ coordinates,
depending polynomially on $t$ and with polynomial
inverse, taking $F_{S(t)}$ to $F'(t)$ by substitution.
Moreover the $\ell_j$ extend to a basis of the dual
using a fixed change of coordinates over $\Z$.
\end{lem}

\begin{proof}
Each $\ell_j^3-6uv_j k_j$ lies in $J$ from
Lemma~\ref{split}. Choose constant linear forms
$b_{ij}(x)$ such that
\[
                  \ell_j^3-6uv_j k_j=\sum_i b_{ij}p_i^2 .
\]
Then
\[
 F_{S(t)}\left(x,\left(w_i+\sum_jt_j b_{ij}(x)\right)_i\right)
                                  =F'(t)(x,w).
\]
This change has a block triangular matrix with identity
diagonal blocks. Its inverse subtracts the indicated
linear combinations. Replacing the forms $v_j$ in the
original coordinate basis by $\ell_j$ changes that basis
by an integral shear. All the $v_j$ are distinct and
neither $u$ nor any $k_j$ is among them, so the inverse
is integral as well.
\end{proof}

Choose the latter, constant basis of the dual and the
dual basis of $X$. The family of algebras attached by
\eqref{table} to $F'(t)$ in these bases has fixed
evaluation pairing. A summand $t_j\ell_j^3$ in the
cubic contributes to the multiplication table by
\begin{equation}\label{singleentry}
                       e_j e_j\ \longmapsto\
                    e_j e_j+t_j\ell_j ,
\end{equation}
where $e_j$ is the basis vector dual to $\ell_j$.
In \eqref{singleentry} the right side denotes the
old product plus the displayed change in the
degree-two output. This follows because the
polarization of $\ell_j^3$ is $\ell_j^{\tens3}$.
No action on any product of other degrees is needed.

\begin{lem}\label{coordinate}
Let $S:X'\to X$ be invertible and $F'=F\circ S$.
Then there is a graded algebra isomorphism
\[
      A_{F'}\longrightarrow A_F,\qquad
   (\alpha,x,\phi,z)\longmapsto
             (\alpha,Sx,(S^{-1})^\vee\phi,z).
\]
It preserves the top-degree coordinate and transports
the three models of algorithms by invertible maps.
If $S$ and $S^{-1}$ depend regularly on the parameter,
the induced maps on list schemes are regular in both
directions.
\end{lem}

\begin{proof}
The product on two inputs of degree one is transported
because $T_{F'}(x,y,z)=T_F(Sx,Sy,Sz)$. Evaluation of
$(S^{-1})^\vee\phi$ at $Sx$ is $\phi(x)$, which gives
the other nontrivial product. The unit and top coordinate
are fixed. Transport of a bilinear algorithm is by the
induced dual maps in the two inputs and the inverse
coordinate change in the output, or the inverse transport
depending on the direction. For a cube, substitution
uses the same change on each factor. These are
regular operations under the stated assumptions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C} for factor lists]
Apply Theorems~\ref{A} and~\ref{B} to the format
$(r,b_0,b_0)$ in the matrix construction, using its
own values of $h,n,D$ from \eqref{sizes}. Set
\[
                              N=D+r.
\]
Proposition~\ref{matrixresult} gives \eqref{test} for the
original algebra. Lemmas~\ref{shear} and~\ref{coordinate}
transport this equality to the family with the table
\eqref{singleentry}.

To give the decoders, first transport a length-$N$
algorithm back to the original algebra. For ordinary
algorithms use the pairing to make an ordinary list
for the unital cubic. Symmetric bilinear algorithms
are included among these, and weighted cubes can
also be expanded into ordinary factors. The decoders
of Theorem~\ref{B} on their respective opens leave
$r$ terms for the array $S(t)$. Pull back the open
cover of Proposition~\ref{matrixresult} there.
Composing the regular maps gives the required
open cover with maps to $P$.

In the other direction start with \eqref{sectionM}
and apply the polynomial encoding of Theorem~\ref{B}.
This gives an ordered weighted-cube section for the
original family, hence a section in each other model
and, by coordinate transport, for the new family.
For the symmetric bilinear section the weight is in
the output rather than in the first factor. In the
encoded list every weight is a fixed unit since the
original $r$ cubes have weight one, the other
labels originate in \eqref{three}, and the remaining
constructions involve only these fixed weights.
For the decoder of this section one may first apply
a fixed termwise rescaling to move the weights into
slot one. This is a regular operation on all ordinary
lists, with no change in their sums. Thus each model
has an open containing the entire image on which
the decoder recovers \eqref{sectionM} and then the
point of $P$.
\end{proof}

\subsection{Algorithms recorded as terms}\label{termsection}

We give the details of the retraction when the factors
of each term are remembered only through their tensor
product. Over a field this removes two redundant
multiplicative parameters per ordinary nonzero term.
Over a ring it also avoids requiring global generators
of line subbundles.

For free modules $U,V,W$ let $\mathcal D$ be the
punctured rank-one cone inside $U\tens V\tens W$,
with the scheme structure given by the $2$ by $2$
minors in the flattenings, away from the zero section.
For a symmetric tensor with the three slots identified,
impose the linear invariance equations for the prescribed
termwise permutations as well. The ordered term scheme
is the fibre of summation from a power of this space.
All constructions are relative over the specified
parameter line or affine space.

\begin{lem}\label{normalize}
Locally on $\mathcal D$ a term is the product of three
factors, unique up to multiplication by three units
with product one. After imposing symmetry in the first
two slots it locally has representatives $(\ell,\ell,c)$.
For full symmetry it locally has representatives
$(\lambda\ell,\ell,\ell)$ with $\lambda$ invertible.
\end{lem}

\begin{proof}
Use the open where the coordinate $a_{ijk}$ of the
term is a unit. On that open the factors can be chosen as
\[
       (a_{i'jk})_{i'},\qquad
       (a_{ij'k}/a_{ijk})_{j'},\qquad
       (a_{ijk'}/a_{ijk})_{k'} .
\]
Indeed one flattening minor gives
$a_{i'j'k'}a_{ijk}=a_{i'jk}a_{ij'k'}$ and another gives
$a_{ij'k'}a_{ijk}=a_{ij'k}a_{ijk'}$. This proves the
factorization. In any other factorization the three
reference coordinates are units since their product
is a unit. Comparing the three reference lines of
coordinates gives precisely the asserted unit
rescalings.

If the first two factors are in equal slots and
exchange fixes the term, uniqueness applied to the
exchanged list makes them proportional by a unit.
Absorb that unit in the third factor. Under all
permutations the three factors are then proportional
by units, which gives the last assertion.
\end{proof}

At length $N$ in Theorem~\ref{C} a zero term over a
residue field is impossible. Otherwise omitting it
would violate the uniform lower bound. The same
holds for the decoded $r$-term lists of $S(t)$ by
the slice lower bound. Even at the intermediate
length $3h+r$ no term vanishes in a fibre, since
Proposition~\ref{cublow} would then leave too few
terms. Thus passage to the punctured cones loses
no point of any of these list schemes.

\begin{prop}\label{termretract}
The retraction in Theorem~\ref{C} holds on the
ordered term schemes in all three models. In fact
it holds with any termwise permutation symmetries
between no condition and full symmetry, after
identifying the slots by the pairing.
\end{prop}

\begin{proof}
For a prescribed sequence of pivots, its admissibility
is an open condition on the term scheme. Verify this
using Lemma~\ref{normalize}. A change of normalized
factors multiplies the tested columns by units,
so the admissibility conditions agree on overlaps.
The corrected terms themselves agree there by
Remark~\ref{projectiveremark}. The transformed triples
may acquire different unit representatives, but
the products are unchanged. This also applies after
the constant rescalings in Proposition~\ref{recover}.
The intermediate terms remain nonzero in residue
fields by the preceding paragraph.

The last decoder only needs the two normalized factors
of a product matrix. Choose the specified label with
unit $00$ direction. Its normalized factors are
unchanged by any unit rescaling. Thus the decoder
on a fixed pivot open with this specified final label
is a well-defined morphism to $P$. These opens cover
the term scheme because they do so in the local
factor descriptions.

The encoding gives actual terms on the entire input
scheme by taking products of the encoded factors.
Its image lies in the open previously specified,
since the unit tests for each pivot hold on the
encoded representatives and the final chosen matrix
has entry $00$ equal to one. Composition with the
decoder is the identity on $P$. The terms in this
section are fully symmetric, and the ordinary decoder
can be restricted to any imposed termwise symmetry.
\end{proof}

This finishes the proof of Theorem~\ref{C}. Throughout
the term statement the order of summands is retained.
The decoder needs a choice of labels and in general
cannot be transferred to an unordered quotient by
simply forgetting this choice.

\section{Infinitesimal and arithmetic tests}\label{applications}

The term retraction is useful for local algebra questions,
whereas \eqref{test} tests all algorithms whether or not
they belong to a particular chart. We separate these
uses to record which conclusions need the full cover.

\subsection{Local rings and tangent maps}

Take $s=0$ and use the version of the construction
over a field $K$ in which six is invertible. Let $P$ be an affine $K$-scheme
of finite type with a $K$-point $p$. Let $\mathcal M$
be any one of the ordered term schemes of length $N$
from Theorem~\ref{C}. Such a length is minimal at the
point by \eqref{test}. Write $q$ for the algorithm
given by the common symmetric section.

\begin{cor}\label{completion}
There are local homomorphisms
\[
           \oo_{P,p}\longrightarrow \oo_{\mathcal M,q}
                    \longrightarrow \oo_{P,p}
\]
with composite the identity. The same holds after
completion at the maximal ideals and after passing to
associated graded rings for their adic filtrations.
The tangent map of the section is split injective.
\end{cor}

\begin{proof}
Apply the local ring functor to the retraction of
Proposition~\ref{termretract}. Each local homomorphism
carries the $j$th power of the source maximal ideal
into the $j$th power of the target maximal ideal.
The identity thus persists on corresponding quotients
and on their inverse limits. For the graded assertion
take the induced maps on consecutive quotients. Dualize
the degree-one maps over $K$ to obtain the tangent
statement.
\end{proof}

For $P=\Spec K[u]/(u^j)$ with $j\ge2$, the image of
$u$ has nilpotence order exactly $j$ in each completed
algorithm ring. Indeed $u^{j-1}$ stays nonzero by
the left inverse. The same argument embeds any
finite-dimensional local $K$-algebra with residue
field $K$ as a retract of such a ring. This remains
true with full symmetry of the terms. The conclusion
is a splitting of maps on local rings. No smoothness
of the fibres of the decoder is required or inferred.

There is a useful smoothness consequence in the
other direction. If $\mathcal M$ were smooth at $q$
over $K$, every infinitesimal lifting problem for the
point $p$ with local Artin test algebras and residue
field $K$ would have a solution. Indeed apply the
section, lift in the smooth open around $q$ and then
apply the decoder. This uses only the infinitesimal
lifting property of a smooth morphism
\cite[Tag 02H6]{stacks}. For the
example $u^j=0$, the point $u=\eta$ over
$K[\eta]/(\eta^j)$ cannot lift to $K[\eta]/(\eta^{j+1})$,
because every lift has $j$th power $\eta^j$.
Thus the indicated algorithm points are singular.

\subsection{Orders of arcs admitting a shortest list}

Take $P$ over the affine line defined by
\begin{equation}\label{roots}
                       u^j=t,\qquad j\ge1 .
\end{equation}
Every geometric parameter has cost $N$ at characteristic
different from two and three. Over the power series
ring $K[[z]]$ at $t=z^q$ with integer $q>0$ the cost
is $N$ if and only if $j$ divides $q$. One direction
follows by taking $z$-adic orders, the other by setting
$u=z^{q/j}$. This is a condition on the existence of
\emph{any} algorithm of the shorter length. A retraction
on a single open would prove only the sufficiency.

The same test can be made at finite precision. In
$K[z]/(z^b)$ the cost is $N$ if $q\ge b$ because the
right side vanishes. If $q<b$ the cost is $N$ exactly
when $j\mid q$. To see necessity, lift a putative
solution to a polynomial in $z$. Its $j$th power has
leading order $q$ since the congruence holds modulo
$z^b$ and $q<b$. The valuation argument applies again.
In particular one can postpone the first failure to
any desired depth by choosing $q$ and then $j>q$.

Finite unions of divisibility conditions also occur.
Use a disjoint union of the schemes \eqref{roots}
with $j$ in a given finite nonempty set. The resulting
scheme is affine and of finite presentation. A point
over a local ring chooses one component, since the
idempotents of the ring are zero and one. Over an
algebraically closed field of characteristic zero the
same description applies to arbitrary arcs of order
$q$. A nonzero series is a monomial times a unit,
and a $j$th root of every unit is obtained by first
taking a root of the constant coefficient and then
solving for successive coefficients with a nonzero
linear coefficient. These are thus exact sets of
possible positive arc orders, with the ambient
algebras always of the same graded type.

\subsection{A one-entry family testing affine feasibility}

For $P$ given by $tu=1$ the cost is $N$ at units
and $N+1$ at nonunits of any local $\base$-algebra.
This time even the field cost need not be constant.
For $P$ given by $u^2=t$, the rational specialization
costs $N$ precisely on the rational squares. Over
$\R$ the corresponding set of parameters is
$[0,\infty)$, and over $\C$ it is the entire line.
All three claims refer to the same rational table.
They illustrate the difference between detecting a
rational solution and detecting a geometric solution.

More generally, if $P$ is affine of finite presentation
over a field $K$ with $6$ invertible, the function
\[
 L\longmapsto \rk_L(\mu_{A\otimes_K L})-N
\]
on extensions $L/K$ can be made exactly the indicator
of $P(L)=\varnothing$. This follows by starting the
construction over $K$ with no parameters. If desired,
conditions $g\ne0$ may be included over fields by an
equation $gv=1$. Over local rings this equation tests
a unit. The distinction is necessary when studying
arithmetic of deformations.

\section{Decision problems and construction size}\label{decision}

We specify one computational interpretation of the
identities. It is independent of the analytic estimates
below. Fix a field $K$ with $6\ne0$ and use constant
symbols from $\base$ interpreted by the canonical map.
An instance of polynomial feasibility consists of a
finite list of arithmetic circuits giving polynomials
in common variables, with the question whether they
have a simultaneous zero over $K$. Addition,
subtraction and multiplication are allowed. Constants
may be specified by integers and powers of $1/6$.
For a precise bit model one may use just constants
$0,1,-1,1/6$ and construct larger constants by gates.

Consider the promise problem whose input is a
multiplication table over the same constants, a
homogeneous basis with the top coordinate specified
and an integer $N$ in binary. The algebra is promised
to be standard graded Gorenstein with Hilbert function
$(1,n,n,1)$ and the given cost is promised to be
one of $N,N+1$. The decision is whether that cost
equals $N$. For the ordinary and symmetric bilinear
models the grading data can be suppressed after
construction.

\begin{thm}\label{complexity}
In each of the three models polynomial feasibility
reduces by a polynomial-time many-one reduction to
the stated promise problem. The same reduction
works simultaneously in all three models and for
every field where six is invertible. Conversely the
test for cost at most a given length in any of
the three models on these inputs reduces in polynomial
time to polynomial feasibility over the same field.
\end{thm}

\begin{proof}
In the forward direction take the circuits as a
description of the equations for $P$ with no parameters.
There is an equation for each gate and an equation
setting each required output to zero. Tying copies
and homogenizing increases the number of variables
and equations at most linearly. Let $L\ge1$ bound
the resulting size. In Section~\ref{matrix} the
dimensions of the rows and columns are $O(L)$ and
the slice count is $O(L^2)$. A dense description
therefore has polynomial size. Each lift of a matrix
unit uses products of pairs of coefficients of the
prepared bilinear system. No elimination of the
circuit variables is needed.

In the transfer of Section~\ref{cubic} the total
input dimension of the three blocks is $O(L^2)$.
There are $O(L^4)$ auxiliary variables and the
dimension of the graded algebra is $O(L^4)$.
Thus even a dense multiplication table has at
most $O(L^{12})$ entries. The coefficients
coming from the input are obtained by copying,
multiplying a bounded number of constants and
summing a polynomial number of these quantities
with fixed denominators arising in polarization.
With bounded gate constants all these entries
have polynomial bit size. The rank threshold
$N=D+r$ is also computable from the dimensions.
Theorem~\ref{C} proves both the promise and
the correctness of the decision.

For the reverse direction, ordinary rank at most
$k$ is given by the list equations of
Section~\ref{conventions}, and the analogous
equations apply to the other two models. There
is no need to encode exponentially many labels
if $k$ is large in binary. For an algebra of
dimension $b$, ordinary rank is at most $b^2$
by the coordinate products. With symmetric inputs
the same bound follows by polarization of the
off-diagonal pairs as in \eqref{pairs}. For cubes
we use the identity
\begin{align*}
 6xyz={}&(x+y+z)^3-(x+y)^3-(x+z)^3-(y+z)^3\\
         &+x^3+y^3+z^3.
\end{align*}
The letters may coincide. It bounds weighted
rank by $7\binom{b+2}{3}$, by expanding the cubic
in monomials. We can cap $k$ at these bounds
before writing the equations. The polynomial
$G_A$ is obtained from the table and the given
coordinate $\epsilon$ by two multiplications
in the algebra on indeterminates. This takes
polynomially many scalar operations and gives
a polynomial-size system of coefficient equations.
\end{proof}

This formulation concerns the existence of a list.
It does not bound the bit size of a shortest list
by the input size. Even over $\R$ or $\C$, a
polynomial number of variables in the equations
does not control the magnitude of their solutions.
The distinction is relevant to the examples of
Sections~\ref{matrixmass}--\ref{examples}.

\begin{cor}\label{np}
Deciding the lower cost in the promise problem is
NP-hard already with bounded gate constants, over
each field in Theorem~\ref{complexity}.
\end{cor}

\begin{proof}
Use the satisfiability problem for Boolean formulas
with three literals per clause \cite{karp}. For a
Boolean variable introduce $x$ with $x^2=x$.
Over a field the possible values are $0,1$.
A negation is $1-x$, and a clause with literal
values $a,b,c$ is imposed by
$(1-a)(1-b)(1-c)=0$. Apply the forward reduction.
\end{proof}

\begin{rem}
Over the real numbers inequalities can also be
included in a feasibility problem by adding witnesses.
For example $g\ge0$ is expressed by $g=y^2$, and
$g>0$ by $gy^2=1$. Such transformations are useful
for decisions. They may increase the sizes of
witnesses without bound near a parameter where an
inequality becomes equality, so they will not be
used indiscriminately in the growth construction.
\end{rem}

\section{Mass at a fixed length}\label{mass}

We now work over $\kk=\R$ or $\C$. All factor spaces
have the Euclidean or Hermitian norm in their
displayed coordinates. In complex spaces the tensors
and all multilinear maps are complex linear in each
slot. There is no conjugation in a polynomial product.
The norm of a linear form is the Euclidean norm of
its coefficient vector. For a trilinear tensor write
$\|S\|_{\rm HS}$ for the square root of the sum
of squares of the absolute values of its coefficients.
Thus
\[
 \|a\tens b\tens c\|_{\rm HS}=\|a\|\,\|b\|\,\|c\|.
\]

For a symmetric bilinear term the mass is
$\|\ell\|^2\|w\|$ when $w$ is its output.
For a weighted cube the mass is $|\lambda|\|\ell\|^3$.
These conventions make the passage from fully
symmetric terms to ordinary tensors isometric
term by term, including the identification by $J$
of Proposition~\ref{algebra}.

\subsection{Existence of minimizers}

\begin{lem}\label{compact}
At every feasible length over $\R$ or $\C$ the infimum
defining mass is attained in each model. Moreover
$m_k(S)\ge\|S\|_{\rm HS}$. For tensors in a common
coordinate space, uniform boundedness of masses along
a convergent sequence of inputs implies feasibility
at the same length in the limit.
\end{lem}

\begin{proof}
The bound is the triangle inequality. Normalize
each nonzero factor to norm one, retaining the product
of its norms as a scalar. In the weighted case retain
the complex or signed weight after normalizing the
direction. The symmetric bilinear case uses the same
direction in the two equal slots. Zero terms can be
represented by arbitrary unit directions and a zero
scalar. Normalized lists of a fixed length with total
absolute weight bounded by $M$ belong to a compact
set. Reconstruction and cost are continuous there.
Passing to a convergent subsequence of a minimizing
sequence proves attainment. The same argument with
varying tensors proves the last assertion.
\end{proof}

In particular $m_k$ with value $+\infty$ at
infeasible tensors is lower semicontinuous, as
are the two symmetric variants. Lower semicontinuity
allows a uniformly bounded input curve to have
unbounded minimum mass on approach to a point where
the mass is finite. It prevents the opposite failure
in which bounded lists approach a tensor with no
list at all of that length.

\begin{lem}[Coordinate comparison]\label{boundedtransport}
If the changes of coordinates in the three factor
spaces have operator norms and inverse operator
norms at most $K\ge1$, the minimum mass at each
length changes by a factor between $K^{-3}$ and
$K^3$. The same holds in constrained models when
the changes respect the model in both directions.
\end{lem}

\begin{proof}
Transport each list termwise and multiply the
three bounds. Apply the bound again to the inverse.
\end{proof}

For example Lemma~\ref{coordinate} acts on dual
spaces by transposes of inverses, also bounded on
a compact parameter domain when the matrices and
their inverses depend continuously on the parameters.
This will apply to Lemma~\ref{shear} on both the
real and the complex unit polydisc.

\subsection{Quantitative substitution}

We first bound the growth in mass in the two
ordinary decoders. In Lemma~\ref{sub} suppose that
the low and high spaces are orthogonal coordinate
subspaces, and the final restrictions have operator
norm at most one. The natural choice of pivots for
a norm estimate can differ from the prescribed
pivots on the algebraic section.

\begin{lem}\label{maxdet}
For a list of length $h_1+h_2+h_3+k$ of the tensor
in Lemma~\ref{sub} there is a decoder on that list
giving a list of $k$ terms of mass at most
\[
                     \prod_{i=1}^3(1+h_i)
\]
times the initial mass.
\end{lem}

\begin{proof}
At the current slot set all zero product terms
to triples of zeros. For the nonzero terms,
normalize the current-slot vectors to unit length,
moving the scalar into another slot. This keeps
their mass. Choose $h_i$ of the high projections
with maximum absolute determinant among all
$h_i$-tuples. Some such determinant is nonzero
by slice independence. Write any remaining high
projection as a combination of this basis.
Cramer's rule expresses each coefficient as a
quotient of two determinants, the numerator
obtained by replacing one column. It follows
that all these coefficients have modulus at
most one.

In \eqref{pivot} the low part of a surviving unit
vector has norm at most one. The correction subtracts
a linear combination of $h_i$ low parts of norm
at most one with coefficients just bounded by
one. Thus the new norm is at most $1+h_i$.
Every other slot in this term is unchanged by
the projection. This bounds the mass at the current
step, including any further zero terms. Repeat
with the new list, renormalizing at each step,
and finally use contractivity of the restrictions.
\end{proof}

A small determinant causes no problem in this
argument. The ratios are controlled on the actual
finite list being decoded. We do not obtain a
uniform operator norm bound for the projection on
the whole ambient space.

\begin{cor}\label{masslower}
For the tensors of Theorem~\ref{A},
\[
        m_r(T)\le (n+2)^3(1+h)^3 m_{D+r}(\mu_{A_T}) .
\]
\end{cor}

\begin{proof}
First use the high coordinates $(\phi,z)$ of
\eqref{diag}, with $n+1$ pivots in each slot.
Then use the $w$ coordinates of \eqref{FT}, with
$h$ in each slot. Both final restrictions are
coordinate projections. Lemma~\ref{maxdet}
applies to each layer.
\end{proof}

\subsection{Balancing the cubic encoding}

The polynomial section operates on ordered factors
without a control on their scales. This is necessary
for retaining the original representatives. A mass
bound must instead be invariant under arbitrary
rescaling of the factors by three numbers of
product one. We will therefore use a second encoding
for this purpose.

\begin{lem}\label{balancedcube}
There is a format-dependent constant $C_1$ such that
\[
                   m_{3h+r}^{\rm W}(F_T)
                            \le C_1(1+m_r(T)).
\]
\end{lem}

\begin{proof}
Let $M_0$ be the mass of a given list for $T$.
Set zero terms to zero. Rescale the three factors
of each nonzero term by positive numbers of product
one so that each norm is the geometric mean of the
three original norms. These factors occupy mutually
orthogonal blocks. Hence the cube of their sum has
mass $3^{3/2}$ times the original product mass. The
total contribution of the first $r$ cubes is
$3^{3/2}M_0$.

Give the cubic coefficient space the norm of its
polarization. The norm of $6T(x^{(1)},x^{(2)},x^{(3)})$
is at most $\sqrt6\,M_0$, since its six polarized
rectangles are orthogonal copies of $T$. The
norm of the error in \eqref{error} is therefore
at most $(\sqrt6+3^{3/2})M_0$. The linear splitting
of Lemma~\ref{split} is fixed and bounded, so
\[
     \sum_j\|b_j\|\le C M_0,\qquad
     \sum_j\|L_j\|\le h+C M_0
\]
for a constant independent of $r$.

For \eqref{three} now use the unit vector
$L_j/\|L_j\|$ in place of $L_j$, and multiply
the three weights by $\|L_j\|$. The left side
is linear in $L_j$, so this is still exact.
There is no zero denominator because $L_j$ has a
unit coordinate in the $w$ block. The $p_j$ have
norm at most $\sqrt2$ and each of the three
directions has norm at most $1+\sqrt2$. Hence the
group mass is at most a fixed multiple of $\|L_j\|$.
Sum these estimates and take a minimum.
\end{proof}

\subsection{A uniform estimate on contractions}

The passage from a cubic to the full product creates
a second numerical issue. The dual basis in
\eqref{evaluation} could be large, and the weight
of a selected cube could be very small. We need to
handle these two effects simultaneously. First we
bound the dual basis using a property special to
the family \eqref{FT}.

\begin{lem}\label{coercive}
There is a constant $C_2$ depending only on the
format such that every vector $v\in X$ satisfies
\[
            \|v\|\le C_2\|T_{F_T}(v,-,-)\|_{\rm HS}.
\]
This bound is uniform over all input tensors $T$,
without a bound on their entries.
\end{lem}

\begin{proof}
Write $v=(q,\eta)$ in the original and auxiliary
blocks. For a coordinate form $p_i$ on the original
space, evaluation of the contraction at the pair
of basis vectors in that coordinate and the
corresponding $w_i$ coordinate gives $p_i(q)/3$.
Thus the mixed entries control $\|q\|$.

On two original vectors within the same block,
the contraction has value
\[
          \tfrac13\sum_j\eta_j p_j(x)p_j(x').
\]
All terms involving $T$ vanish because these two
arguments are in the same block. These entries
recover $\eta$ by the fixed inverse of the square
basis map, as in Lemma~\ref{surj}. The resulting
linear recovery map on the selected entries is
independent of $T$. Its norm gives the estimate.
\end{proof}

\begin{lem}\label{dualbound}
Consider a weighted list for $F_T$ of mass $M-1$
with all active directions normalized to unit
length. There is a basis $\ell_1,\dots,\ell_n$
among those directions whose dual vectors $v_i$
satisfy
\[
                            \|v_i\|\le C_2 M .
\]
\end{lem}

\begin{proof}
Choose a basis with largest absolute determinant
among the unit directions of nonzero weight. A
basis exists by Lemma~\ref{basischoose}. For
every active direction $\ell$ the quantity
$\ell(v_i)$ is its $i$th coefficient in that
basis, hence of modulus at most one by the
column replacement argument of Lemma~\ref{maxdet}.
It follows that
\[
 \|T_{F_T}(v_i,-,-)\|_{\rm HS}
    =\left\|\sum_j \lambda_j\ell_j(v_i)
                    \ell_j\tens\ell_j\right\|_{\rm HS}
    \le\sum_j|\lambda_j|\le M.
\]
Apply Lemma~\ref{coercive}.
\end{proof}

\subsection{A scaled four-cube formula}

For each selected term $\lambda\ell^3$ use its
dual coordinate $y$ on the $\phi$ variables.
By Lemma~\ref{dualbound}, $\|y\|\le C_2M$. Choose
\begin{equation}\label{scales}
    u=M,\quad v=\lambda/2-M,\quad
    \rho^2=-u/v,\qquad \beta=1/M,\quad t=1/2 .
\end{equation}
Since $|\lambda|\le M-1$, one has
$M/2\le |v|\le 3M/2$. Over $\R$ the scalar $v$
is negative, so the required square root is real.
Over $\C$ either root works. In both cases
$|\rho|\le\sqrt2$.

Use the four cubes
\begin{align}
 u\big((\ell+t\alpha+\beta y)^3+
       (\ell-t\alpha-\beta y)^3\big)&\nonumber\\[-2pt]
 {}+v\big((\ell+\rho\beta y)^3+
       (\ell-\rho\beta y)^3\big)& .\label{scaledfour}
\end{align}
Their sum is
\begin{equation}\label{scaledrhs}
             \lambda\ell^3+6\alpha\ell y+6ut^2\alpha^2\ell .
\end{equation}
Indeed the three required scalar identities are
\[
        2(u+v)=\lambda,\qquad
        u+v\rho^2=0,\qquad 2ut\beta=1 .
\]
All four directions have bounded norm by
Lemma~\ref{dualbound} and \eqref{scales}, and the
absolute weights are at most $3M/2$.
The number of selected groups is fixed at $n$.

For the final correction use $z'$ of \eqref{last}
with the new scalars $u,t$. Its norm is at most
$1+nM/2$. Substitute $z'/\|z'\|$ into \eqref{last}
and multiply every weight by $\|z'\|$.
The left side is linear in $z'$ and $z'$ has a
unit $z$ coordinate. Thus the cost of this last
group is $O(M)$. The unselected cubes together
cost at most $M-1$. This proves
\begin{equation}\label{unitmass}
            m_{q+3(n+1)}^{\rm W}(G_{A_T})
                      \le C_3(1+m_q^{\rm W}(F_T))
\end{equation}
at every feasible length $q$. Crucially, \eqref{scales}
does not divide by an individual weight.

\begin{proof}[Proof of Theorem~\ref{D}]
For a feasible input length combine
Lemma~\ref{balancedcube} with \eqref{unitmass} for
the upper bound. Intermediate inequalities hold
by termwise inclusion and the pairing isometry.
The ordinary lower bound follows from
Corollary~\ref{masslower} and the unit coefficient
in $\tau_{A_T}(1,1,\omega)$, which makes
$m_{D+r}(\mu_{A_T})\ge1$. In particular one may use
\[
                   c_0=\frac1{1+(n+2)^3(1+h)^3}.
\]
If the input length is infeasible, the ordinary
output length is infeasible by Theorem~\ref{A}.
The extended inequalities follow in that case as
well.
\end{proof}

\section{The least mass and the size of a witness}\label{matrixmass}

We return to the matrix construction of
Section~\ref{matrix}. Parameters may now have real or
complex values, with $|t_j|\le1$. Keep the prepared
system fixed. The estimates in this section depend on
the chosen presentation of the scheme, including its
auxiliary gates. This dependence is useful because
a choice of presentation can change the size of the
smallest tuple representing a solution.

\subsection{A two-sided estimate}

Let $Z_t$ be the affine solution set of the prepared
equations before duplicating variables, taken over the
field $\kk$. It includes the values of $\tau_j$ and
of all gate variables. For $\zeta=(\zeta_1,\ldots,\zeta_u)$
write
\[
                 L(\zeta)=1+\sum_{j=1}^u|\zeta_j|^2 .
\]
Define
\begin{equation}\label{wtdef}
             W(t)=\min_{\zeta\in Z_t} L(\zeta),
                 \qquad\min\varnothing=+\infty .
\end{equation}
The minimum is attained when the set is nonempty since
the set is closed and $L$ has compact sublevel sets.

\begin{prop}\label{witnessmass}
For positive constants independent of the parameters
one has
\[
              r^{-1}W(t)\le m_r(S(t))\le C_4 W(t).
\]
The value $m_{r+1}(S(t))$ is bounded above by a constant
independent of $t$.
\end{prop}

\begin{proof}
For the lower bound suppose a list
\eqref{smatrix} of length $r$ is given. At the $00$
entry of the last slice its coefficients satisfy
\[
                 1=\sum_{\nu=1}^r
                       c_{\nu,r}\,u_{\nu,0}v_{\nu,0}.
\]
One summand has modulus at least $1/r$. Apply
Lemma~\ref{readmatrix} to this label. Both normalized
vectors have initial coordinate one and the same
prepared tuple $\zeta$ in the original coordinates
after that initial coordinate. Auxiliary row and
column entries need not all vanish, but can only
increase the norms. We obtain
\begin{align*}
 \|c_\nu\|\|u_\nu\|\|v_\nu\|
 &\ge |c_{\nu,r}u_{\nu,0}v_{\nu,0}|\,
      \|u_\nu/u_{\nu,0}\|\|v_\nu/v_{\nu,0}\|\\
 &\ge r^{-1} L(\zeta)\ge r^{-1}W(t).
\end{align*}
This gives the lower bound on every list, even if the
other terms have cancellations in the last slice.

For the upper bound use a minimizing tuple $\zeta$
and zero auxiliary rows and columns in
\eqref{sectionM}. Both factors of $M$ then have
norm $W(t)^{1/2}$, so its Hilbert norm is $W(t)$.
The vector of coefficients of $P_*-M$ has norm
at most
\[
                 C\big(\|P_*\|_{\rm HS}+W(t)\big)
\]
by the constant linear map of
Lemma~\ref{constantbasis}. The norm of $P_*$ is
bounded on the unit polydisc. Each $H_\nu$ has a
fixed factorization, so the mass of
\eqref{sectionM} is at most a constant times $W(t)$,
using $W(t)\ge1$. If the tuple set is empty,
Proposition~\ref{matrixresult} gives the corresponding
infinite value. The last assertion is
Lemma~\ref{fallback}.
\end{proof}

The duplication of the variables in the matrix
construction has a quantitative effect. A large entry
of the witness is present in both normalized vectors.
This gives a square in \eqref{wtdef}, with a lower
bound on the contribution of a single term. Merely
knowing that the witness could be read rationally
from the list would give no such bound.

\begin{thm}[Quantitative affine test]\label{quantaffine}
Consider the multiplication table of Theorem~\ref{C}
for a fixed prepared system over $\base$.
Write $M_l(t)$ for the minimum mass at length $l$ in
any one of the three models. On the real and complex
closed unit polydiscs there are constants $c,C>0$ with
\begin{equation}\label{wittransfer}
              c W(t)\le M_N(t)\le C W(t),\qquad
                          M_{N+1}(t)\le C .
\end{equation}
The constants may be taken simultaneous for all three
models over both fields.
\end{thm}

\begin{proof}
Before the coordinate changes use Theorem~\ref{D}
at lengths $r$ and $r+1$ of the starting array.
At length $r$ the extra one in \eqref{growth} is
absorbed by $W(t)\ge1$, using
Proposition~\ref{witnessmass}. The lower bound is
for all ordinary algorithms and the upper bound
is by weighted cubes. Apply Lemma~\ref{boundedtransport}
to the polynomial shear and its inverse from
Lemma~\ref{shear} and to the fixed integral basis
change. Both directions are bounded on the indicated
compact domains. There are just two ground fields
under consideration, so choose the weaker constants.
\end{proof}

\subsection{Changing a prepared system}

Suppose two prepared systems for the same parameter space
have polynomial maps between their solution sets, over
the parameters, in both directions. On the unit polydisc
a polynomial map of tuple degree at most $d$ has
\[
                1+\|\zeta'\|^2
                     \le C(1+\|\zeta\|^2)^{\max(d,1)} .
\]
Thus the logarithmic growth for the two preparations is
comparable up to degree factors, but in general exact
exponents cannot be inferred from a polynomial
isomorphism of the underlying schemes.

\begin{ex}\label{presentation}
For one parameter $t$ impose $tu=1$. At $t\ne0$ the
least witness cost is comparable to $|t|^{-2}$ for
$|t|\le1$. Adjoin the redundant coordinate $v=u^q$
for some integer $q>1$, with successive multiplication
gates. This is still an isomorphic affine family over
$t$. Its least witness cost is now comparable to
$|t|^{-2q}$. Indeed the tuple contains $v$ and all
intermediate coordinates have magnitude at most
$|t|^{-q}$ on the punctured unit disc.
\end{ex}

The corresponding table families have different sizes.
They agree in their lower-cost decision after subtracting
their respective thresholds. Section~\ref{realization}
uses a particular order of multiplication so that extra
gates do not accidentally change the exponent one
wishes to realize.

\section{Radial limits of semialgebraic costs}\label{radial}

We prove the upper assertion of Theorem~\ref{E} with
a slightly more precise conclusion. The issue here
is that some of the $w_j$ may be irrational and some
may vanish. A Puiseux expansion for each algebraic
parameter curve individually would not establish
a finite rational subdivision independent of all these
choices.

\subsection{Semialgebraicity}

For fixed dimensions and a polynomial family of
tensors with real parameters, the graph of the minimum
mass at a fixed feasible length is semialgebraic.
The assertion applies also over $\C$ after splitting
the coefficients into real and imaginary parts.
To see this directly, introduce a nonnegative variable
for the norm of each factor, with its square set
equal to the sum of the squared real coordinates
and, when present, squared imaginary coordinates.
Write the list equations, the symmetry conditions
and the equation for the sum of the products of
the norms. The set of attainable masses is the
projection of the resulting semialgebraic set.
By Lemma~\ref{compact} its finite minimum is attained.
Consequently the graph is obtained by requiring
attainment and excluding attainment of any smaller
number. These are semialgebraic conditions by
real quantifier elimination \cite{tarski,seidenberg,bcr}.

More generally, with no assumption of constant minimum
length, the parameter sets of the possible minimum
lengths are semialgebraic by the same projection
argument. Their number is finite by the coordinate
bounds in Section~\ref{decision}. Taking the finite
union of the graphs restricted to the corresponding
sets shows that the mass at the actual minimum
length is semialgebraic too. For the realization
theorem we will keep the length fixed.

\subsection{The exponent and its leading constant}

Let $f:(0,1]^s\to[1,\infty)$ be a finite-valued
semialgebraic function. No continuity of $f$ is
assumed. In this section $z$ tends to zero through
positive real values. We analyze the graph of the
strict comparison $f(t)>Y$ by finitely many signs.

\begin{thm}\label{radialtheorem}
There is a finite rational polyhedral fan subdividing
$\R_{\ge0}^s$ such that on the relative interior of each
cone $\sigma$ there is a rational linear form
$\lambda_\sigma$ and a number $c_\sigma>0$ with
\begin{equation}\label{asymp}
       \lim_{z\downarrow0}
          z^{\lambda_\sigma(w)} f(z^w)=c_\sigma .
\end{equation}
The linear form is nonnegative on the cone.
The leading constant is algebraic over the field
generated by the real coefficients in a quantifier-free
description of $f(t)>Y$. The limit in \eqref{asymp}
is asserted separately for each fixed $w$.
\end{thm}

\begin{proof}
Fix such a description. Its atomic tests are signs
of finitely many polynomials
\[
             p(t,Y)=\sum_{(\alpha,j)\in I_p}
                              a_{\alpha j}t^\alpha Y^j ,
\]
with like monomials already combined. Identically
zero polynomials can be removed by evaluating their
sign conditions. For $Y=z^{-q}$ the exponents of
$z$ are
\begin{equation}\label{affineweights}
                 \alpha\cdot w-jq .
\end{equation}
For fixed $w,q$, order these finitely many exponents
and sum coefficients at equal exponents. The eventual
sign is the sign of the first nonzero sum in increasing
order of exponents, or zero if they all vanish.
This follows by dividing the expression by the
smallest power with nonzero coefficient.
In particular, the comparison eventually has a
well-defined truth value $B(w,q)$.

For fixed $w$, this truth value is nonincreasing in
$q$ because $z^{-q}$ increases with $q$ for $0<z<1$.
It is true for $q<0$ since $f\ge1$. It is false
for sufficiently large $q$ as we now verify.
In each polynomial group terms by degree $j$ in
$Y$. Within a group fix the lowest exponent
$\alpha\cdot w$ with nonzero total coefficient,
discarding groups that cancel identically along
this ray. For large $q$ the surviving group of
largest $j$ determines the eventual sign. This
is also the sign of that polynomial for a fixed
sufficiently small $z$ and all sufficiently
large positive $Y$ depending on $z$, since the
leading coefficient in $Y$ has that sign.
The same comparison works simultaneously for the
finite list of polynomials, including polynomials
identically zero along the ray. At every fixed $z$
the comparison $f(z^w)>Y$ is false for all
sufficiently large $Y$. Thus $B(w,q)$ is eventually
false as $q$ increases.

For a given $w$ the order of \eqref{affineweights}
can change as a function of $q$ only at the values
\begin{equation}\label{criticalq}
            q=\frac{(\alpha-\alpha')\cdot w}{j-j'}
                 \quad (j\ne j')
\end{equation}
formed from pairs in one polynomial. Include $0$
in this finite list. The nonincreasing Boolean
function $B(w,q)$ has a threshold $E(w)$ among
these values, true below it and false above it.
It follows directly that
\[
              \lim_{z\downarrow0}\frac{\log f(z^w)}
                                            {\log(1/z)}
                          = E(w).
\]
Indeed test at $q=E(w)\pm\delta$ with $\delta>0$.
No decision at equality is required.

For uniformity in $w$, subdivide the orthant by the
ordering of the linear forms \eqref{criticalq}
and zero, and by the signs of all differences
$(\alpha-\alpha')\cdot w$ for monomials with
equal $j$. These are homogeneous rational
hyperplane cuts. On each relatively open cone
all sign decisions on the successive open
intervals of $q$ are the same, since all weak
orderings of the weights in each interval are
fixed. Thus $E(w)=\lambda_\sigma(w)$ for one
of the listed forms on each such cone.
Nonnegativity extends to its closure by continuity
of this one linear form.

For the leading constant, replace $Y$ by
$Cz^{-E(w)}$, with $C>0$. At each tied exponent
the coefficient sum is now a polynomial in $C$.
The eventual truth of the comparison depends
only on $C$ and the relative interior of the cone.
At a tie retain the entire polynomial, omitting it
only if it vanishes identically. For all sufficiently
large $C$ the sign of the first nonzero polynomial
is that of its highest nonvanishing coefficient.
This agrees with the eventual sign for
$q=E(w)+\delta$ for sufficiently small $\delta>0$.
Within the tied exponent group the monomials with
the largest $j$ come first, and the ordering of
different groups is unchanged. If a polynomial
at a tied exponent was identically zero, cancellation
was already exact separately for each $j$, and
that cancellation persists after the perturbation.
For all sufficiently small $C>0$ the same reasoning
using the smallest $j$ gives the signs for
$q=E(w)-\delta$.

The eventual comparison is therefore true at
small positive $C$ and false at large $C$. By
monotonicity it has a positive finite threshold
$c_\sigma$. As $C$ varies the sign decisions can
change only at roots of one of the finitely many
nonzero coefficient polynomials. This gives the
algebraicity assertion. Testing at positive constants
on either side of $c_\sigma$ tending to it proves
\eqref{asymp}.
\end{proof}

\begin{cor}\label{fan}
For any of the minimum masses in Theorem~\ref{E}
the exponent exists, is homogeneous of degree one
and is linear with rational coefficients on the
relative interiors of a finite rational subdivision.
If the exponent is continuous, these forms agree
on common faces.
\end{cor}

\begin{proof}
Apply Theorem~\ref{radialtheorem} to $f=1+M$.
Each relative interior is invariant under positive
scaling, and at $w=0$ the function $f(z^w)$ is
constant. Continuity makes the value on each
closed cone equal to the extension from its relative
interior.
\end{proof}

This proves the first assertion of Theorem~\ref{E}.
The proof also explains a potential difficulty in
extrapolating from generic radial directions.
On a wall some of the coefficients of \eqref{affineweights}
can cancel exactly. Lower semicontinuity of the
original mass is insufficient to rule this out.
An explicit discontinuous example will be given
in Section~\ref{examples}.

\section{Realizing continuous radial exponents}\label{realization}

We now prove the converse. The construction will give a
uniform estimate for all parameter values in the punctured
polydisc.
Throughout, $s\ge1$ and the domain of the desired exponent
is the closed positive orthant $\R_{\ge0}^s$.

\subsection{A lattice representation}

We use the following form of the piecewise linear
representation theorem \cite{ovch}. We include a proof to
specify the handling of chamber walls and rational
coefficients.

\begin{lem}\label{lattice}
Let $g$ be continuous on the orthant and linear with
rational coefficients on the cones of a finite polyhedral
subdivision. There are finite nonempty sets $I,J_i$
and rational linear forms $\lambda_{ij}$ such that
\begin{equation}\label{latticeeq}
                   g(w)=\min_{i\in I}\max_{j\in J_i}\lambda_{ij}(w).
\end{equation}
Each form may be taken among the linear components of $g$.
\end{lem}

\begin{proof}
Let $L_1,\ldots,L_q$ be the forms on the full-dimensional
pieces, extended linearly to the ambient vector space.
Continuity gives a representation by at least one
of them at every point, including points on the boundary.
At $x$ in the orthant put
\[
       I_x=\{j:L_j(x)\le g(x)\},\qquad
       H_x(w)=\max_{j\in I_x}L_j(w).
\]
Then $H_x(x)=g(x)$. We claim $g(y)\le H_x(y)$ for
all $y$. If this fails, go along the segment from
$x$ to $y$, with parameter $t$ from zero to one.
There is a last $t_0<1$ at which the functions agree.
On a small open interval just to the right of $t_0$,
one linear form $L_j$ represents $g$ and is strictly
above $H_x$. The existence of such an interval follows
from the finite polyhedral subdivision, also if the
segment runs in a face. This index $j$ is outside $I_x$,
so $L_j(x)>H_x(x)$. At $t_0$ it gives equality by
continuity. If $t_0=0$ this is already impossible.
Otherwise the concave function $L_j-H_x$ on the
segment is positive at zero and at a point to the
right of $t_0$. It cannot vanish at $t_0$. This
contradiction proves the claim.

There are finitely many distinct $I_x$. Take the
minimum of the associated $H_x$. It is at least $g$
by the claim, and equality at each point follows by
using that point for $x$.
\end{proof}

If $g\ge0$, adjoining the zero form to each maximum
in \eqref{latticeeq} preserves $g$. The sets of
forms are allowed to include coefficients of both
signs. Negative coefficients are needed even for
some nonnegative exponents, for example
$\max(0,w_1-w_2)$.

\subsection{One rational linear form}

For a vector of parameters with $0<|t_k|\le1$, put
\[
              x(t)=(\log(1/|t_1|),\ldots,\log(1/|t_s|)).
\]
For a nonnegative integral vector $a$ write
$t^a=\prod_k t_k^{a_k}$. Fix a rational linear form
$\lambda(w)=\sum_k c_k w_k$. Choose a positive integer
$q$ divisible by four times a common denominator of
the $c_k$. Then
\[
         a_k=\tfrac q2\max(c_k,0),\qquad
         b_k=\tfrac q2\max(-c_k,0)
\]
are even nonnegative integers. Introduce a variable
$u$ with the equation
\begin{equation}\label{monomial}
                          t^a u^q=t^b.
\end{equation}
The quotient on the right after division by $t^a$
is positive for every real nonzero parameter tuple,
and is nonzero over the complex field. The equation
therefore has a solution over both fields at every
such tuple. Every solution satisfies
\begin{equation}\label{powercontrol}
                       |u|^2=\exp(\lambda(x(t))).
\end{equation}
The even exponents make this a statement about all
sign choices for real parameters.

For the preparation of \eqref{monomial} first form the
powers and products for $t^a$ and $t^b$ using the pinned
parameter variables. All intermediate values have
modulus at most one on the closed unit polydisc.
Starting with $t^a$, multiply by $u$ a total of $q$
times, one factor at a time. In particular no separate
variable for $u^q$ is introduced. The magnitudes in
this last sequence are
\[
                  |t^a|,\ |t^a||u|,\ \dots,\ |t^a||u|^q.
\]
They are monotone and both endpoints are at most
one at a solution. Thus every one of the intermediate
coordinates is bounded by one. The only potentially
large coordinate is $u$ itself.

The number of these gates is immaterial for the
existence of a realizing family. Using repeated
squaring on $u$ would be a more economical arithmetic
circuit in some cases, but it would destroy the
just-proved control on intermediate magnitudes.

\subsection{Several alternatives without spurious growth}

For a representation \eqref{latticeeq} of $g\ge0$,
impose a separate copy of \eqref{monomial} with
variable $u_{ij}$ and exponents $a_{ij},b_{ij},q_{ij}$
for each $\lambda_{ij}$. The equations for one fixed
$i$ should hold simultaneously, and the choice of $i$
should be free. We also require an alternative for the
boundary where some parameter vanishes.

Introduce selectors $\delta_0$ and $\delta_i$ for
$i\in I$, with $0$ a fresh label. Impose
\begin{equation}\label{selectors}
   \delta_i^2=\delta_i,\qquad
   \delta_i\delta_j=0\ (i\ne j),\qquad
                      \delta_0+\sum_{i\in I}\delta_i=1
\end{equation}
where the first two equations include the label zero.
The zero alternative has the single additional condition
\begin{equation}\label{zeroalternative}
                     \delta_0\prod_{k=1}^s t_k=0.
\end{equation}
For each ordinary alternative impose
\begin{equation}\label{alternative}
 \begin{split}
 (1-\delta_i)u_{ij}&=0,\\
 \delta_i\big(t^{a_{ij}}u_{ij}^{q_{ij}}-t^{b_{ij}}\big)&=0
                      \qquad(j\in J_i).
 \end{split}
\end{equation}
All monomials in parameters here use the pinned
variables in the preparation. In the second line
use the order of multiplication specified above.
In an inactive alternative we have $u_{ij}=0$.
All its gates are then bounded even before
multiplication of the final residual by $\delta_i$.
The sums and products for the selectors have bounds
depending only on the finite structure of the
presentation.

Let $W(t)$ be \eqref{wtdef} for this preparation.
The choice of actual variables rather than just
equations matters in the next estimate.

\begin{prop}\label{realwitness}
For the real and complex unit polydiscs the prepared
system has a solution at every parameter. There
are constants $c,C>0$ such that whenever every
coordinate of $t$ is nonzero,
\begin{equation}\label{localprofile}
       c\,\exp(g(x(t)))\le W(t)\le C\,\exp(g(x(t))).
\end{equation}
On the union of coordinate hyperplanes $W(t)$ is
bounded above independently of $t$.
\end{prop}

\begin{proof}
On a coordinate hyperplane select $\delta_0=1$,
all other selectors zero and all $u_{ij}=0$.
Every gate value has a fixed bound by construction.
This proves the statement there.

Off the hyperplanes exactly one ordinary selector
must be one by \eqref{selectors}--\eqref{zeroalternative}.
If its index is $i$, formula \eqref{powercontrol}
shows that the quantity $1+\|\zeta\|^2$ is at least
\[
             \max\left(1,\ \max_{j\in J_i}
                                \exp(\lambda_{ij}(x(t)))\right).
\]
This is at least $\exp(g(x(t)))$ for every choice of
$i$. Conversely choose an $i$ realizing the minimum
in \eqref{latticeeq}. Choose roots of \eqref{monomial}
for its variables, and put the other variables zero
as prescribed by \eqref{alternative}. Every auxiliary
gate has bounded absolute value by the monotone
multiplication order and the inactive-branch bounds.
All the $|u_{ij}|^2$ are bounded above by
$\exp(g(x(t)))$ on the active branch.
The number of coordinates is fixed and $g\ge0$.
Summing the bounds proves \eqref{localprofile}.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{E}]
Apply the construction of Theorem~\ref{C} to the
specified preparation. Proposition~\ref{realwitness}
shows that all three lengths are $N$ over either
field everywhere on the closed unit polydisc.
By Theorem~\ref{quantaffine}, for each of the three
models the minimum mass satisfies
\begin{equation}\label{uniformprofile}
            M_N(t)\asymp\exp(g(x(t)))
                          \qquad(0<|t_i|\le1).
\end{equation}
The comparison constants hold for all these parameters
at once. Substitution of $t=z^w$ gives
$x(t)=w\log(1/z)$. Homogeneity gives
\[
                   M_N(z^w)\asymp z^{-g(w)}.
\]
The limit in \eqref{exponent} is $g(w)$, including
where $g(w)=0$. Boundedness at length $N+1$ follows
from the second assertion in \eqref{wittransfer}.
The equations use only integer coefficients before
the fixed transformation over $\base$. This gives
the claimed rational family simultaneously over
the two fields.
\end{proof}

\subsection{Equivalent growth data on arbitrary paths}

The estimate in \eqref{uniformprofile} also allows
directions to change with the parameter. For example
suppose $\gamma(z)$ is a curve in the punctured
unit polydisc, with $z\downarrow0$ and
\[
             \frac{\log(1/|\gamma_j(z)|)}{\log(1/z)}
                        \longrightarrow w_j<\infty
                   \qquad(1\le j\le s).
\]
By continuity and homogeneity,
\[
       \lim_{z\downarrow0}\frac{\log(1+M_N(\gamma(z)))}
                                      {\log(1/z)}=g(w).
\]
This conclusion does not require an algebraic curve.
If in addition $|\gamma_j(z)|\asymp z^{w_j}$ for
each $j$, the minimum mass itself is comparable
to $z^{-g(w)}$. Indeed $g$ is Lipschitz on the
orthant, since it is obtained by finite maxima
and minima of linear forms. The error in $x(\gamma(z))$
from the vector $w\log(1/z)$ is bounded, hence the
error in $g$ is bounded before exponentiation.

This pathwise statement is specific to the constructed
families. The upper classification of
Section~\ref{radial} uses exact monomial paths,
on which ties of exponents are evaluated at equal
leading coefficients. Fixed multiplicative constants
in the parameters can remove such ties.

\section{Examples and consequences for stability}\label{examples}

\subsection{All positive rational powers on one line}

For a direct version of the one-parameter construction
let $p>0$ be rational and choose integers $a,q>0$
with $a$ even and $2a/q=p$. Take
\begin{equation}\label{simplebranch}
                         t(t^a u^q-1)=0 .
\end{equation}
On the punctured unit disc all solutions have
$|u|^2=|t|^{-p}$, and real solutions exist on both
sides of zero. At zero one can use $u=0$.
Prepare the product $t^a u^q$ by forming $t^a$
and then multiplying by $u$ successively. The
bound on the intermediate values is one by the
same monotonicity as above. Thus one obtains a
family $A(t)$ in a single variable entry with
\[
         M_N(t)\asymp |t|^{-p}\quad(0<|t|\le1),
         \qquad M_N(0)<\infty,\qquad
         \sup_{|t|\le1}M_{N+1}(t)<\infty .
\]
All these statements apply to ordinary, symmetric
bilinear and fully symmetric lists. For instance
$p=1/3$ is obtained by $a=2$, $q=12$.
The fractional exponent comes from the choice of
root in the witness before the two copies are
introduced.

The linear bound on a one-entry perturbation of the
table is particularly simple. In the Hilbert norm
on the full multiplication array,
\[
                      \|\mu_{A(t)}-\mu_{A(0)}\|_{\rm HS}=|t|.
\]
The coefficient one in Theorem~\ref{C} is used here.
Thus this example assigns the power of the norm
of the input change itself, independently of any
chosen reparametrization of the curve.

\subsection{Two parameters with competing witnesses}

Let $g(w_1,w_2)=\min(w_1,w_2)$. The realizing family
has masses comparable to
\[
              \min(|t_1|^{-1},|t_2|^{-1})
                    =\frac1{\max(|t_1|,|t_2|)}
\]
when both coordinates are nonzero. One may choose
the less costly of two witness systems. In contrast,
using both witness systems simultaneously gives the
larger exponent $\max(w_1,w_2)$. Both families have
constant minimum length across the coordinate axes.

As an example with a negative coefficient, let
$g(w)=\max(0,w_1-w_2)$. One equation
$t_1^2 u^4=t_2^2$ away from the axes gives
$|u|^2=|t_2|/|t_1|$ and thus minimum mass
comparable to $\max(1,|t_2|/|t_1|)$. Here growth
in one parameter can be compensated by approaching
zero sufficiently quickly in another.

\subsection{A discontinuity on a wall}\label{wall}

To see why the continuity hypothesis in the
closed-cone classification matters, take
\begin{equation}\label{wallinput}
                   t_1(t_1-t_2)(t_1u-1)=0 .
\end{equation}
For $t_1\ne0$ and $t_1\ne t_2$ there is a unique
$u=t_1^{-1}$. On $t_1=0$ or $t_1=t_2$ take $u=0$.
The preparation computes $t_1u$ first. Every gate
other than $u$ stays bounded at these witnesses,
including on the two exceptional sets. The transfers
give an affine table with two varying entries, all
three lengths constant and
\[
            E(w_1,w_2)=
           \begin{cases}
               2w_1,& w_1\ne w_2,\\
               0,&w_1=w_2 .
           \end{cases}
\]
At $w_1=w_2>0$ the exponent has a downward jump.
Moreover the paths $(z,z)$ and $(z,2z)$ have
the same limiting logarithmic direction and
different asymptotic growth laws. This verifies
directly that a radial theorem over arbitrary
families cannot use limiting logarithmic directions
alone.

\subsection{Cancellation in every shortest algorithm}

Some consequences of the mass bounds can be stated
without choosing a particular way to write the
factors. Let $S=\sum_{\nu=1}^N R_\nu$ be any
shortest expression, with each $R_\nu$ a pure
tensor under the pairing identification. Then
\[
        \max_\nu\|R_\nu\|_{\rm HS}
            \le\sum_\nu\|R_\nu\|_{\rm HS}
            \le N\max_\nu\|R_\nu\|_{\rm HS}.
\]
It follows that the best possible largest term
has exactly the radial exponent of the minimum
mass. For the families above the input tensor
is bounded. When the exponent is positive the
large terms must cancel one another.

More precisely, let $K$ bound the Hilbert norm
of the tensor on the compact parameter set.
If the largest term has norm $L$ and $N>1$,
the second-largest term has norm at least
\[
                            \frac{L-K}{N-1}.
\]
This follows by separating the largest term
and bounding the norm of the sum of the
others. In the example \eqref{simplebranch}
at least two terms in every shortest algorithm
therefore have norm bounded below by a fixed
multiple of $|t|^{-p}$ for all sufficiently
small nonzero $t$.

There is also an exact first-order statement
for independent scalar errors in the terms.
For a fixed list of pure tensors define the
quantity
\[
             \mathcal E(R_1,\ldots,R_N)
             =\sup_{|\eta_\nu|\le1}
                   \left\|\sum_\nu\eta_\nu R_\nu\right\|_{\rm HS}.
\]
The domain of the errors is the real or complex
unit disc in the respective model. Choosing a single
nonzero error and then using the triangle inequality
gives
\[
     N^{-1}\sum_\nu\|R_\nu\|_{\rm HS}
           \le\mathcal E(R_1,\ldots,R_N)
           \le\sum_\nu\|R_\nu\|_{\rm HS}.
\]
The same exponent therefore governs the least
worst-case absolute error divided by the allowed
scalar perturbation size in this model. This is
a conclusion for independent term perturbations.
A floating-point implementation can have correlations
and additional errors in the formation of the
linear measurements, as emphasized in the general
stability framework of \cite{dailim}.

\section{A smaller construction when the socle may grow}\label{smaller}

The one-dimensional socle in Theorem~\ref{A} makes the
fully symmetric comparison possible. If only the two
bilinear costs are required there is a smaller construction
in which the radical of each fibre has cube zero. We give
the exact cost and its mass analogue for comparison.

\subsection{From mixed blocks to squares}

Use a three-way array $T$ with $p$ specified slices
$M_i$ of format $a'\times b'$. They need not be
linearly independent. Let
\[
      n'=a'+b',\qquad
      h'=\binom{a'+1}{2}+\binom{b'+1}{2},\qquad
      s'=h'+p .
\]
Write $V=B^{a'}\oplus B^{b'}$ and $Z=B^{s'}$.
For the two diagonal blocks take a basis of squares
$P_j=\ell_j\tens\ell_j$ as in \eqref{pairs}, with
the coordinate forms first. Define a symmetric
bilinear map $\beta:V\times V\to Z$ by its
ordered output slices
\begin{equation}\label{beta}
 P_1,\ldots,P_{h'},\qquad
       \begin{pmatrix}0&M_i\\M_i^t&0\end{pmatrix}
                       \quad(1\le i\le p).
\end{equation}

\begin{lem}\label{betarank}
Over a local $\base$-algebra
\[
                        \rk(\beta)=\sr(\beta)=h'+\rk(T).
\]
A list with $h'+r$ terms for $\beta$ reduces on pivot
opens to an ordinary list of $r$ terms for $T$.
\end{lem}

\begin{proof}
Treat the first $h'$ output coordinates as the only
high space in Lemma~\ref{sub}. The independent
slices are the diagonal-block basis. Project
the left input to the first block and the right
input to the second. This kills every diagonal-block
correction and gives $T$ in the remaining output
coordinates. The lemma proves the lower bound.

For the upper bound write the array with the output
factor first as $\sum_i c_i\tens u_i\tens v_i$.
Lift the two input forms to a single direction
$(u_i,v_i)$ on $V$. The square gives the desired
mixed blocks together with $u_i\tens u_i$ and
$v_i\tens v_i$ in the pure blocks.
Embed $c_i$ into the last $p$ coordinates of $Z$
as $\bar c_i$ and write
\[
             \begin{pmatrix}
              u_i\tens u_i&0\\0&v_i\tens v_i
             \end{pmatrix}
                         =\sum_j d_{ij} P_j .
\]
With $e_j$ the basis vectors of $Z$ use the
symmetric list
\begin{equation}\label{betalist}
       \sum_i (u_i,v_i)^{\tens2}\tens\bar c_i
        +\sum_j P_j\tens\left(e_j-\sum_i d_{ij}\bar c_i\right).
\end{equation}
Its first $h'$ output coordinates are the required
squares. Its last $p$ coordinates have the correct
mixed blocks and zero diagonal blocks.
\end{proof}

The coefficients $d_{ij}$ depend polynomially on the
input factors. The lower decoder using the last $h'$
terms in \eqref{betalist} as pivots recovers the
original ordered representatives up to permutation
of the tensor slots. Indeed the pivot high matrix
is the identity and the mixed terms have zero high
coordinates in the output.

\subsection{Adjoining the unit}

Define $C_T=B\oplus V\oplus Z$ with multiplication
\begin{equation}\label{radicalproduct}
 (\alpha,x,z)(\delta,y,w)
      =(\alpha\delta,\ \alpha y+\delta x,\
                       \alpha w+\delta z+\beta(x,y)).
\end{equation}
All triple products of positive-degree elements
vanish, giving associativity. The positive ideal
has cube zero. Over fields it is the radical and
its annihilator is exactly $Z$. Indeed a nonzero
scalar component multiplies a nonzero vector of
$Z$ nontrivially, and every nonzero component in
$V$ is detected by a coordinate square in
\eqref{beta}. If the $M_i$ are independent in
each residue field, the slice span has dimension
$s'$ in every fibre and the degree-one products
generate $Z$ by evaluation. In that case $C_T$
is standard graded with Hilbert function
$(1,n',s')$ on fibres.

\begin{thm}\label{smalleridentity}
Over every local $\base$-algebra, the costs of
\eqref{radicalproduct} satisfy
\begin{equation}\label{smallerformula}
 \rk(\mu_{C_T})=\sr(\mu_{C_T})=
                 2s'+1+n'+h'+\rk(T).
\end{equation}
Over $\R$ and $\C$, putting $D'=2s'+1+n'+h'$,
there are constants $c',C'>0$ depending only on
the format such that
\begin{align}
 c'(1+m_r(T))&\le m_{D'+r}(\mu_{C_T})
                 \le m_{D'+r}^{\rm sym}(\mu_{C_T})\nonumber\\
              &\le C'(1+m_r(T)).\label{smallermass}
\end{align}
\end{thm}

\begin{proof}
In the two inputs of \eqref{radicalproduct} declare
the coordinates of $Z$ high. In the output declare
the scalar and $V$ components high. No term has
two high slots. The high input slices are the unit
evaluation on the other side times the output basis
of $Z$. The high output slices are
\[
       \alpha\delta,\qquad \alpha y_i+\delta x_i
                              \quad(1\le i\le n').
\]
All the specified slice families are independent.
Dropping the two scalar inputs after elimination
kills all their corrections and leaves $\beta$.
Lemma~\ref{sub} gives a cost of at least
$2s'+1+n'+\rk(\beta)$. Lemma~\ref{betarank} gives
the required bound.

Start the symmetric algorithm with \eqref{betalist},
so each coordinate product $x_i y_i$ is among the
individual scalar products already computed.
Its output vector in $Z$ may depend on the input
list, which does not prevent reusing the product.
Add $\alpha\delta$ and the $n'$ products
\[
                     (\alpha+x_i)(\delta+y_i).
\]
Subtracting $\alpha\delta$ and $x_iy_i$
gives $\alpha y_i+\delta x_i$. For each of the
$s'$ coordinates of $Z$ add the two products
\[
                     (\alpha+z_j)(\delta+w_j),
                          \qquad z_jw_j .
\]
Their difference minus $\alpha\delta$ is the
required linear part of the $j$th output in $Z$.
The same linear functional is used on the two
inputs of every new product. Counting
them gives \eqref{smallerformula}.

For the mass lower bound apply Lemma~\ref{maxdet}
in these two substitution steps with high ranks
$s',s',1+n'$ in the first application and only
$h'$ in the second. The coefficient of
$\alpha\delta$ bounds the starting mass below by one.

For the upper bound set zero terms to zero and
rescale each nonzero pair $u_i,v_i$ in the original
list to have equal norm, keeping their product
and $c_i$ fixed. The lifted square has mass
$2\|u_i\|\|v_i\|\|c_i\|$. By boundedness of the
fixed change of coordinates, $\sum_j|d_{ij}|$
is at most a constant times $\|u_i\|\|v_i\|$
after this balancing. Consequently the sum of
norms of the output vectors of the pure terms in
\eqref{betalist} is at most
\[
                     h'+C\sum_i\|c_i\|\|u_i\|\|v_i\|.
\]
The pure square directions are fixed. The extra
output coefficients used to reuse coordinate
products for the $V$ component are fixed as well.
The additional products for the unit have total
mass bounded solely in terms of $n',s'$. This
proves \eqref{smallermass}.
\end{proof}

\subsection{A quadratic dimension bound for point tests}

For $T=S(t)$ from Section~\ref{matrix}, the $p=r$
slices are independent on every fibre. Thus $C_T$
is standard graded. In \eqref{beta} each parameter
initially varies a pair of transposed entries in
the last output slice. Let $u_i,v_i$ denote the
two coordinate forms at the varying position
for parameter $t_i$. Distinct parameters use
disjoint pairs. Replace that last output slice
by itself plus
\[
                   \sum_i t_i(u_i^{\tens2}+v_i^{\tens2}).
\]
This adds a linear combination of the pure slices
and is effected by an invertible shear of $Z$
with polynomial inverse. The same shear on the
degree-two input coordinates gives an algebra
isomorphism since the unit acts as the identity
on $Z$. The varying part is now exactly
$\sum_i t_i (u_i+v_i)^{\tens2}$. A constant
integral change of basis in $V$ makes the forms
$u_i+v_i$ coordinate forms, so each parameter
occurs in one square in a single output.

\begin{cor}\label{quadraticdim}
For a prepared system of size $L$ as in
Section~\ref{decision}, the point test \eqref{test}
for ordinary and symmetric bilinear multiplication
can be implemented in dimension $O(L^2)$ with
radical-cube-zero fibres and one varying entry
per parameter. The two mass estimates in
\eqref{wittransfer} hold for this family with its
own length threshold.
\end{cor}

\begin{proof}
We have $a'=b'=b_0=O(L)$ and $p=r=O(L^2)$.
Thus $n'=O(L)$, $h'=O(L^2)$ and $s'=O(L^2)$.
Use Proposition~\ref{matrixresult} and
Theorem~\ref{smalleridentity} with the coordinate
changes just described. For the mass estimates
use Proposition~\ref{witnessmass} and the uniform
bounds for these coordinate changes on the compact
parameter domains.
\end{proof}

In this family the socle generally has dimension
greater than one. The perfect scalar-valued
multiplication pairing of Theorem~\ref{A} is no
longer available. The gain in dimension therefore
comes with a change in the symmetry question.
The proof of Theorem~\ref{smalleridentity} also
does not give a product description of the local
rings of shortest lists.

\section{Sharpness within the construction and scope}\label{scope}

Two parts of the overhead in Theorem~\ref{A} admit
simple optimality statements. They concern specified
ways of building the product. They do not imply a
minimum dimension among all possible embeddings of
the tensor rank problem.

\subsection{The repeated-block correction space}

Return to the three blocks $Q_1,Q_2,Q_3$ over a
field of characteristic different from two and
three. Consider any subspaces
$V_i\subseteq\Sym^2 Q_i^\vee$. Suppose that, for
every triple of forms $a_i\in Q_i^\vee$, one can
correct the cube of their sum using linear multiples
of the permitted quadrics. More precisely, suppose
\begin{equation}\label{necessaryspace}
             (a_1+a_2+a_3)^3-6a_1 a_2 a_3
                         \in Q^\vee(V_1+V_2+V_3).
\end{equation}
The right side denotes the span of products of
a linear form and one of the indicated quadrics.

\begin{prop}\label{optimalspace}
Under \eqref{necessaryspace} each $V_i$ must be
the full $\Sym^2 Q_i^\vee$. Thus the $h$ auxiliary
directions of Section~\ref{cubic} are minimal among
linearly independent lists of single-block quadrics
satisfying this correction requirement.
\end{prop}

\begin{proof}
Fix $i$ and a different block $j$. Project to
multidegree two in block $i$ and one in block $j$.
The projected right side is $V_i\tens Q_j^\vee$.
The projected left side is $3a_i^2 a_j$.
Fix a nonzero $a_j$ and evaluate its factor on
a vector where its value is one. It follows that
$a_i^2\in V_i$ for every $a_i$. Squares span all
quadrics by \eqref{pairs}.
\end{proof}

The projection argument is specific to
single-block quadrics. More general choices
of the encoding of an individual term need not
satisfy \eqref{necessaryspace}. The distinct
role of the second overhead $3(n+1)$ can be
seen already on the diagonal cubic
$F=\sum_{i=1}^n x_i^3$. Its two ranks are $n$
by contraction and the displayed list, so
Theorem~\ref{sandwich} makes the contribution
of the unit exactly $3(n+1)$ for that algebra.

\subsection{A comparison with the extra tensor alone}

Consider the form $G$ in \eqref{diag} and extend
$T_F$ by zero in the larger format. One may first
bound the rank of $T_G-T_F$ and then add a list
for $T_F$. This is the type of comparison made
in \cite[Proposition 15.1]{ganz}, in a family with
additional geometric hypotheses. There, the rank
of the extra tensor is bounded by $6n+3$. The
same elementary upper bound here follows just by
writing every permutation of the three inputs
in the patterns $(0,1,2)$ and $(0,0,3)$ separately.

Even without knowing its exact rank, one can see
why treating the extra tensor separately is costly
for the fully symmetric upper bound. The high
slots in the proof of Theorem~\ref{sandwich} are
dual to $X^\vee\oplus B\omega$. To use $3(n+1)$
additional cubes one has to combine the mixed terms
with cubes already paid for in $F$. The following
lower bound makes this precise.

\begin{prop}\label{extra}
Over a field of characteristic different from two
and three, let $n\ge1$ and put
\[
                      H=6\alpha\phi(x)+3\alpha^2 z .
\]
Then $\rk(T_H)\ge 4n+3$. In particular even an
ordinary list for $T_H$ alone costs strictly more
than the overhead in Theorem~\ref{sandwich}.
\end{prop}

\begin{proof}
Use the algebra \eqref{table} with the zero cubic,
dropping the generation requirement \eqref{contraction}.
The formula still defines a finite-dimensional
commutative associative unital algebra. Its positive
ideal is nilpotent with field quotient, so the
algebra is local. Its pairing is still the same
permutation pairing, and the trilinear multiplication
form is $T_H$. The Alder--Strassen bound
\cite{as,blaser} gives
$2\dim A-1=4n+3$.
\end{proof}

Thus a strategy that pays for the cubic and this
separate tensor by concatenation cannot prove the
desired bound. The unit identity uses the additional
freedom to replace a basis of existing cubes rather
than keep them as individual terms of the unital
algorithm.

\subsection{Limits of the conclusions}

The equality between ordinary and fully symmetric
ranks for the constructed tables uses the equality
\eqref{cubrank}. For a general concise cubic the
two ends of \eqref{sand} may differ, and our proof
gives only the displayed inequalities. The maps on
algorithm schemes yield a retraction on an open,
which need not describe all choices of pivots or
all components of a minimum scheme. The bounded
mass in the longer lists is a statement about the
existence of those lists. It does not assert that
every longer algorithm is well conditioned.

The scalar unit is also significant for the
normalization of mass. Its fixed coefficient
supplies the lower bound by one in
Theorem~\ref{D}. The radial exponents are invariant
under polynomial coordinate changes with bounded
inverse on the compact parameter domain by
Lemma~\ref{boundedtransport}. A change singular
on the coordinate hyperplanes would not preserve
the estimates by this argument.

\section*{Research and authorship statement}
David Ganz sponsored and directed the research. AI systems
developed the mathematical arguments and drafted and revised
the manuscript, including the checks of the proofs and
references. The review was informal. No independent human
verification or formal verification is claimed.

\end{document}